\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\U}{\mathsf U}
\newcommand{\W}{\mathsf W}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\hatf}{\operatorname{hat}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\ca}{\operatorname{cap}}

\title[One record for many local questions]{One record for many local questions\\ that almost commute}
\author{Chris Ozols}
\date{January 4, 2027}
\subjclass[2020]{81P15 (primary), 15A27, 15A45 (secondary)}
\keywords{joint measurability, almost commuting operators, local effects, incompatibility}

\begin{document}

\begin{abstract}
A question about a finite system of particles is an operator $P$ with $0\le P\le1$ that acts on only a few of them. A record is one measurement with finitely many outcomes, made before a question is chosen, with a probability of the answer yes for each question and outcome. Its error at a question is the operator norm of the difference between the question and the operator that the record realizes. We consider finite lists of questions, each on at most $k$ particles of dimension at most $d$, with any overlap and repetition, such that all commutators have norm at most $\delta$. For any number of particles and questions there is a record with error at every question at most $\min(4/9,2\sqrt\delta)$ if $k=d=2$, $C(k,d)\,\delta^{1/(2k-2)}$ if $k\ge2$, $C(d)\,\delta^{d/(2d-2)}$ if $k=1$, $d\ge2$, and $3\delta$ if $k=1$, $d=2$. The record for $k\ge2$ with the second bound can be stored at the particles: each holds one of $b(k,d)$ values, and an answer reads only the values at the particles of its question. If $k=d=2$, there are commuting questions on the same particles within $3\sqrt\delta$. We also prove lower bounds that are close to known results or follow from them. For $0<\delta\le\sqrt3/4$ and $\eta>0$ there is a list of two-qubit questions for which every record has error at least $\sqrt\delta/(2\cdot3^{1/4})-\eta$ at some question. For $d\ge2$ and $0<\delta\le1/2$ some list on one particle of dimension $d$ has this property with $c(d)\,\delta^{d/(2d-2)}$, $c(d)>0$. So for lists of any length the exponents for $k\le2$ cannot be improved. There are $n$ commuting one-qubit questions for which error at most $\eps\le1/2$ needs at least $2^{n(1-h(\eps))}$ outcomes, $h$ the binary entropy. For $k\ge3$ the best exponent is not known. The constants for general $k,d$ are very large. The theorems have been proved in Lean~4. The question and the proofs were found by AI systems, see Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Question and answer}
Take a finite list of yes-or-no questions about many particles. Each question concerns only a few particles, any number of questions may touch the same particle, and any two questions almost commute. We ask whether the written outcome of one measurement, made before a question is chosen, can answer each of them almost as well as a direct test.

The answer is yes, with an error that does not depend on the numbers of particles and questions. A question is an operator $P$ with $0\le P\le1$, and a direct test in the state $\rho$ gives the answer yes with probability $\tr(\rho P)$. The error is the largest difference, over all states, between this probability and the one obtained from the record. Let all commutators of two questions have operator norm at most $\delta$. If each question concerns at most two qubits, the error is at most $\min(4/9,2\sqrt\delta)$. If each concerns at most $k\ge2$ particles of dimension at most $d$, it is at most $C(k,d)\,\delta^{1/(2k-2)}$. If each concerns one particle of dimension at most $d$, where $d\ge2$, it is at most $C(d)\,\delta^{d/(2d-2)}$, and at most $3\delta$ for qubits. For lists of any length the exponents for $k=1,2$ are best possible (Table~\ref{tab:exp}).

The record for groups of $k\ge2$ particles can be stored at the particles. Each particle holds one of $b(k,d)$ values, and the answer to a question reads only the values at the particles that the question concerns. So the number of bits in the outcome is at most proportional to the number of particles, and for a fixed error below $\frac12$ no smaller order is enough in the worst case. For pairs of qubits we also find questions on the same qubits that commute exactly and lie within $3\sqrt\delta$ of the given ones.

\begin{table}[ht]
\begin{tabular}{lll}
\hline
each question concerns at most & error at most & exponent of $\delta$\\
\hline
one qubit & $3\delta$ & $1$, best possible\\
one particle, dimension $\le d$, $d\ge2$ & $C(d)\,\delta^{d/(2d-2)}$ & $d/(2d-2)$, best possible\\
two qubits & $\min(4/9,2\sqrt\delta)$ & $1/2$, best possible\\
two particles, dimension $\le d$, $d\ge2$ & $C(2,d)\,\delta^{1/2}$ & $1/2$, best possible\\
$k\ge3$ particles, dimension $\le d$, $d\ge2$ & $C(k,d)\,\delta^{1/(2k-2)}$ & best one unknown, at most $1/2$\\
\hline
\end{tabular}
\medskip
\caption{Upper bounds for finite lists of any length.}\label{tab:exp}
\end{table}

\subsection*{Why ask, and what was known}
In~\cite{Ozo26} every question on a list can be answered almost perfectly from each of several separate traces of a system, and still no record does much better than guessing. The questions there act on the whole system. But many natural questions, such as those about single energy terms, concern few particles, and their number grows with the system. So it matters whether locality makes one record possible. Most known bounds grow with the number of questions, in total or at one particle. Exceptions are bounds for pairs of qubits if no two questions have the same support: the exponent $1/3$ of Faisal, Natarajan and Poremba~\cite{FNP26}, and the exponent $1/2$ in three texts of December 2026~\cite{Zha26,Tru26,Che26}.

\subsection*{Earlier results in more detail}
\emph{Bounds that depend on the list.} Hastings~\cite[Section~VII]{Has09} measures $N$ Hermitian matrices of norm at most $1$, with commutators of norm at most $\delta$, softly one after the other. The mean-square error is at most a constant times $(N-1)\delta$. Chao, Reichardt, Sutherland and Vidick~\cite[Theorem~3.2]{CRSV17} move $n$ projections with commutators of norm at most $\eps\le1/(32n)$ by at most $8n\eps$ and obtain commuting projections. For $m$ unitary operators, a bound of Gerhold and Shalit~\cite[Definition~1.1 and Corollary~3.4]{GS24} for the one-sided relaxed dilation distance to a commuting tuple has the order $\sqrt\delta$ with a factor $m-1$. Arad~\cite[Lemma~2.2 and the proof of Theorem~1.4]{Ara11} treats projections on pairs of $d$-dimensional particles on a graph of degree $D$. There are commuting Hermitian operators nearby if the commutators are small enough, depending on $d$ and $D$, and no explicit rate is given.

\emph{Pairs of qubits.} By~\cite[Theorem~5.1]{FNP26}, if Hermitian terms of norm at most $1$ act on distinct sets of at most two qubits and have commutators of norm at most $\eps\le1$, then there are commuting Hermitian terms on the same sets within $200\,\eps^{1/3}$, for any number of terms at a qubit. Measuring these gives a record with exponent $1/3$ if no two questions have the same support. In Section~1.5 the authors write that preliminary AI-assisted investigations suggest a refinement ``with an $O(\sqrt\varepsilon)$ rounding error'', and that this suggestion ``remains unverified, is not a result of the present paper, and requires a complete proof''. The authors say that their result is specific to qubits, and they ask whether rounding extends to higher locality or local dimension. Their Appendix~A has two terms of which one must be moved by at least $\sqrt\eps/2$ to make them commute.

Three texts of December 2026 give proofs of this suggestion, also for distinct sets. They were public before this paper. All three were made with AI, and none has appeared in a refereed journal as far as we know. Zhang~\cite[Theorem~1]{Zha26} gives commuting terms within $8\sqrt{\delta_i}$, where $\delta_i$ is the largest norm of a commutator of term $i$ with another term. The same construction gives $k4^{k-1}\sqrt{\delta_i}$ for distinct sets of at most $k$ qubits that share pairwise at most one qubit~\cite[Corollary~3]{Zha26}. Chen~\cite{Che26} bounds the change of the sum of $m$ terms by $2m\sqrt{3\eps}$, and that of each term by $2\sqrt{3\eps}$. A community review at Physics Commons~\cite{ZC26}, also made mostly with AI, confirms this and improves the bound for the sum to $2m\sqrt{2\eps}$. Both constructions average over conjugations by unitary operators, so effects stay effects. An issue of a GitHub repository~\cite{Tru26} states the bound $2^{3/4}\sqrt\eps$ for each term, with a written proof that its authors call handwritten and not certified. Commutators are normalized there as here, the terms can have any norm, and no norm increases. So the bound can be applied to the operators $P_i-\frac12$, and for distinct supports its constant is better than our $2$ and $3$.

What we add for pairs of qubits concerns repeated supports, that is, many different questions on the same pair: the constant $2$ for a record and the constant $3$ for commuting questions. The order $\sqrt\delta$ for repeated supports, with larger constants, can also be obtained in a few lines from a remark of Chen~\cite[Section~2]{Che26}, that terms with the same support can be treated as one group: the same conditional expectations then act on all terms of a group, so the commutators inside a group stay of order $\delta$, and Lemma~\ref{lem:small} below, whose effects lie in the algebra generated by the given ones, makes each group commute. With the scaling at the end of Section~\ref{sec:comm} this also gives a bound of order $\sqrt{\delta_i}$ for each question by its own commutators. The bound $4/9$ follows in a few lines from a formula for classical shadows~\cite[Eq.~(S44)]{HKP20}, see Section~\ref{sec:pairs}.

\emph{Storage at the particles.} A record with a bounded entry for each particle, whose answers read only the entries at the particles of the question, is also given by the joint measurements of Pauli strings of McNulty, Maciejewski and Oszmaniec~\cite{MMO23}. Classical shadows from one-qubit measurements~\cite{HKP20} store the outcome in the same way. Their estimates can lie outside $[0,1]$, and after a rescaling they give a record, as in our proof of the bound $4/9$. In both cases the operators need not almost commute, and the answers have a noise that depends on the number of qubits of the operator and does not become small with the commutators.

\emph{Lower bounds.} Theorem~\ref{thm:qubits}(b) follows in a few lines from the bound of Anshu, Gosset and Morenz~\cite[Lemma~5]{AGM20} for the largest eigenvalue of a sum of singlet projections on a star. Theorem~\ref{thm:general}(b) follows in a few lines from the bound of Nayak~\cite[Theorem~2.3]{Nay99} on random access codes. The exponent in Theorem~\ref{thm:one}(b) follows from results of Sekatski~\cite{Sek24} and of Nguyen and G\"uhne~\cite[Appendix~C]{NG20} on noisy measurements. Details are given in Sections~\ref{sec:star}, \ref{sec:general} and~\ref{sec:one}.

\emph{Other questions.} Amounts of white noise or loss that make all measurements of certain kinds in dimension $d$ compatible are given in~\cite{Sek24,SGUB23,CBUT26,BN18}. These results do not involve commutators. Grinko and Uola~\cite{GU25} give a necessary condition for an exact common record of any finite set of qubit effects, and it is sufficient if the effects have trace $1$. For a fixed number of matrices of any size, the distance to commuting ones in the normalized Hilbert--Schmidt norm is studied in~\cite{BK26,Tan27}.

\subsection*{Idea of the proofs}
Suppose that the questions are measured one after the other. A question that comes late can be disturbed by every earlier one that shares a particle with it. So the usual bound for its error grows with the number of questions at a particle, and this number is not bounded here. Three devices replace the long sequence.

\emph{One particle.} All questions are answered by one measurement of a random direction in the space of the particle. A question is, up to a number, a sum of multiples of projections onto directions. If the outcome lies close to one of its directions, in a region that is large if the multiple is small, the answer is yes with a suitable probability. The total weight of these regions must be at most one. This holds because, if the commutators are small, the directions with larger multiples lie close to the vectors of one orthonormal basis.

\emph{Pairs of qubits.} At each qubit we look at the two supports whose questions depend most strongly on it. If at most one support depends on it with strength at least $\sqrt\delta/2$, the qubit is given to a support that depends on it most strongly, and all others replace it by its average. If two supports do, the commutators force all questions at this qubit to be nearly diagonal along each of two axes, and the qubit is measured once along one of the two, chosen with a biased coin. All supports share this outcome. What remains are separate measurements on disjoint sets of at most two qubits, one for each support. If one always uses the axis of the second of the two supports, similar choices change the questions themselves into commuting ones.

\emph{Groups of $k$ particles.} Fix a set of particles and look at the parts that questions leave on it when their other particles are held in fixed states. A bounded number of these parts spans all others, apart from those of questions that meet a bounded set of further particles. The questions with these parts act as representatives. For each support we measure parts on certain smaller sets first. Once their values are known, a question can be replaced by one that acts only on the particles that none of these smaller sets contains. Each particle is then used in this way by only a bounded number of supports. So each measurement is disturbed by a bounded number of others. The measurements are made in order of the size of the sets. Then the final questions follow, in classes by the size of the gaps between eigenvalues, the class with the largest gaps first. Each result is stored at one of the particles on which its measurement acts. If no particle is left for a final question, its result is determined by the results on the smaller sets.

\subsection*{Plan}
Section~\ref{sec:results} states the results and their limits. Theorem~\ref{thm:qubits} is proved in Sections~\ref{sec:tools} to~\ref{sec:star}, and a reader who wants only this theorem can stop there. The bound $3\delta$ in Theorem~\ref{thm:one} is proved in Section~\ref{sec:qubit}, the rest in Section~\ref{sec:one}. Section~\ref{sec:general} proves Theorem~\ref{thm:general} and uses only Section~\ref{sec:tools}.

\section{The results}\label{sec:results}

\subsection*{Questions, records and errors}
A \emph{system} is a finite set $V$ of sites with a space $\C^{d_v}$, $d_v\ge1$, for each site $v$. Operators act on the tensor product $\cH$ of these spaces. We write $\norm\cdot$ for the operator norm and $[A,B]=AB-BA$. An operator is \emph{supported} on $E\subseteq V$ if it acts as the identity on all sites outside $E$.

An \emph{effect} is an operator $P$ with $0\le P\le1$. It describes a question with the answers yes and no. In the state $\rho$, where $\rho\ge0$ and $\tr\rho=1$, a direct test gives the answer yes with probability $\tr(\rho P)$. For integers $k,d\ge1$ and $\delta\ge0$, a \emph{$(k,d,\delta)$-list} is a finite family $(P_i)_{i\in I}$ of effects on a system with $1\le d_v\le d$ for all $v$ such that each $P_i$ is supported on some set of at most $k$ sites and $\norm{[P_i,P_j]}\le\delta$ for all $i,j$. The supports may overlap and repeat in any way.

A \emph{record} for a finite family $(P_i)$ of effects on a space consists of a measurement, that is, finitely many operators $M_z\ge0$ with $\sum_zM_z=1$, and of numbers $p_i(z)\in[0,1]$. The measurement is made before a question is chosen. If its outcome was $z$, question $i$ is answered with yes with probability $p_i(z)$. So the record \emph{realizes} the effects $R_i=\sum_zp_i(z)M_z$. Its \emph{error} at question $i$ is
\[
\norm{P_i-R_i}=\max_\rho\,\bigl|\tr(\rho P_i)-\tr(\rho R_i)\bigr| .
\]
This is the largest change in the probability of the answer yes, over all states of the system, including entangled ones, when the direct test is replaced by the record.

\subsection*{Theorems}

\begin{theorem}[Pairs of qubits]\label{thm:qubits}
\begin{enumerate}
\item[(a)] For every $\delta\ge0$, every $(2,2,\delta)$-list has a record with error at most $\min(4/9,2\sqrt\delta)$ at every question.
\item[(b)] Let $0<\delta\le\sqrt3/4$ and $\eta>0$. There are an integer $n$ and a $(2,2,\delta)$-list $P_1,\dots,P_n$ on $n+1$ qubits $0,1,\dots,n$, with $P_j$ supported on $\{0,j\}$, such that every record has error at least $\sqrt\delta/(2\cdot3^{1/4})-\eta$ at some question.
\item[(c)] Let $(P_i)$ be a finite family of effects on a system whose sites have dimension at most $2$, and let $P_i$ be supported on a set $E_i$ of at most two sites. Let $\delta_i=\max_j\norm{[P_i,P_j]}$. There are effects $A_i$, with $A_i$ supported on $E_i$, that commute pairwise and satisfy $\norm{P_i-A_i}\le3\sqrt{\delta_i}$ for every $i$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Groups of $k$ particles]\label{thm:general}
\begin{enumerate}
\item[(a)] Let $k\ge2$ and $d\ge1$. There are a constant $C>0$ and an integer $b\ge1$ that depend only on $k$ and $d$ and have the following property. Let $\delta\ge0$, let $(P_i)$ be a $(k,d,\delta)$-list on a system with the set $V$ of sites, and let $P_i$ be supported on a set $E_i$ of at most $k$ sites. Then the list has a record with error at most $C\,\delta^{1/(2k-2)}$ at every question, whose outcomes are the families $z=(z_v)_{v\in V}$ of numbers $z_v\in\{1,\dots,b\}$, and for which $p_i(z)$ depends only on the numbers $z_v$ with $v\in E_i$.
\item[(b)] Let $n\ge1$, and let $P_j$ be the projection $\proj1$ of the $j$th of $n$ qubits, $1\le j\le n$. Let $0\le\eps\le\frac12$. Every record with error at most $\eps$ at each of these $n$ questions has at least $2^{n(1-h(\eps))}$ outcomes, where $h(\eps)=-\eps\log_2\eps-(1-\eps)\log_2(1-\eps)$ and $h(0)=0$.
\end{enumerate}
\end{theorem}

\begin{theorem}[One particle]\label{thm:one}
\begin{enumerate}
\item[(a)] Let $d\ge2$. There is a constant $C>0$ that depends only on $d$ such that, for every $\delta\ge0$, every $(1,d,\delta)$-list has a record with error at most $C\,\delta^{d/(2d-2)}$ at every question.
\item[(b)] Let $d\ge2$. There is a constant $c>0$ that depends only on $d$ such that, for every $0<\delta\le1/2$, there is a $(1,d,\delta)$-list on a single site of dimension $d$ for which every record has error at least $c\,\delta^{d/(2d-2)}$ at some question.
\item[(c)] For every $\delta\ge0$, every $(1,2,\delta)$-list has a record with error at most $3\delta$ at every question.
\end{enumerate}
\end{theorem}

The bound $2\sqrt\delta$ is $1/10$ at $\delta=1/400$, and it is below $4/9$ for $\delta<4/81$. For comparison, the record that answers yes with probability $1/2$ whatever happens has error at most $1/2$. A $(2,2,\delta)$-list is also a $(k,d,\delta)$-list for all $k,d\ge2$. So by Theorem~\ref{thm:qubits}(b) no exponent above $1/2$ is possible in Theorem~\ref{thm:general}(a) for $k,d\ge2$, and the exponent for $k=2$ is best possible. By Theorem~\ref{thm:one}(b) the exponent in Theorem~\ref{thm:one}(a) is best possible. It is $1$ for $d=2$ and $3/4$ for $d=3$, and it tends to $1/2$ as $d\to\infty$.

In Theorem~\ref{thm:qubits}(c) the joint spectral projections of the $A_i$ give one projective measurement on the original space that answers every question with error at most $3\sqrt{\delta_i}$. If all commutators have norm at most $\delta$, this is at most $3\sqrt\delta$. A question that commutes with all others is not changed.

In Theorem~\ref{thm:general}(a) each site $v$ stores one number $z_v$, and question $i$ is answered from the numbers at the sites of $E_i$. Only this random outcome is counted: the list, the measurement and the table of the answers $p_i$ are known in advance. The outcome is stored site by site, but the measurement need not be made site by site. The questions in Theorem~\ref{thm:general}(b) commute and concern one qubit each, so they are a $(k,d,0)$-list for all $k\ge1$ and $d\ge2$. Hence, for a fixed error below $\frac12$, a number of bits that is linear in the number of sites is needed in the worst case, even if every answer may read the whole outcome.

\subsection*{Limits of the result}
For $k\ge3$ we do not show that the exponent $1/(2k-2)$ is the best one, and it is open here whether one positive exponent works for all $k$ and $d$. For qubits and distinct supports that share pairwise at most one qubit, the exponent $1/2$ holds for every $k$ by~\cite[Corollary~3]{Zha26}. The constants for general $k$ and $d$ are far too large for practical use. Only the bounds for qubits have usable constants, and between $\sqrt\delta/(2\cdot3^{1/4})$ and $2\sqrt\delta$ nothing is decided. The lower bounds for the error concern lists of any length. For lists of bounded length they say nothing, and their effects are not projections, except at the largest $\delta$ allowed. The error is measured question by question. Nothing is said about the joint statistics of the answers, about the state after the measurement, or about how hard the measurement is to carry out. Commuting questions on the original space are given here only for questions on at most two qubits. In all other cases we give a record. Whether such a rounding to commuting terms extends to higher locality or local dimension is asked in~\cite[Section~1.5]{FNP26}. For questions on two or more particles and an error of order $\sqrt\delta$ this is open as far as we found, apart from the case of~\cite[Corollary~3]{Zha26}. The questions must be local on the full tensor product. Questions that are local only after restriction to a code or a constrained subspace are not covered.

If each question overlaps only few others, the soft measurements of Hastings~\cite[Section~VII]{Has09} give a better bound for $k\ge3$. Let the support of each question meet the supports of at most $D\ge1$ others, and let $0<D\delta\le1$. Measure the questions one after the other as there, with windows of half-width $\ell$, where $\sqrt{D\delta}\le\ell\le2\sqrt{D\delta}$ and $2/\ell$ is an integer. The measurement of $P_j$ has operators $M_n\ge0$ that are functions of $P_j$ with $\sum_nM_n^2=1$. Answer $P_j$ with the center of the window $n$ that was found, or with the nearest number in $[0,1]$. Done alone, the measurement of $P_i$ then realizes an effect $R$ with $\norm{R-P_i}\le\ell$. Later measurements do not change this, and an earlier one of $P_j$ replaces an operator $X$ by $\Phi_j(X)=\sum_nM_nXM_n$. The maps $\Phi_j$ do not increase norms, and $\Phi_j(P_i)=P_i$ if $P_j$ commutes with $P_i$. For the at most $D$ other $j$ we have $\norm{\Phi_j(P_i)-P_i}\le C\delta/\ell$ with a numerical constant $C$, by~\cite[Eq.~(76)]{Has09} with $O=1$. Applying the maps one after the other, we see that the error at $P_i$ is at most $\ell+CD\delta/\ell\le(2+C)\sqrt{D\delta}$. For $k\ge3$ this is of smaller order than $\delta^{1/(2k-2)}$ if $D$ is of smaller order than $\delta^{-(k-2)/(k-1)}$.

\section{Tools}\label{sec:tools}

\subsection*{Simple facts about records}
\begin{itemize}
\item[(r1)] If $P$ is a number $c$ times the identity, the answer $c$ is exact and needs no measurement. The constant answer $1/2$ has error at most $1/2$ for every effect.
\item[(r2)] Let a measurement $(M_z)$ be given. If $R$ and $R'$ are realized by it with answers $p$ and $p'$, then $1-R$ and $(1-\tau)R+\tau R'$ for $0\le\tau\le1$ are realized with answers $1-p$ and $(1-\tau)p+\tau p'$.
\item[(r3)] Effects that commute pairwise have a record with error $0$, given by their joint spectral projections. So the upper bounds in Theorem~\ref{thm:qubits}(a) and Theorem~\ref{thm:one} hold for $\delta=0$, and we assume $\delta>0$ in their proofs.
\item[(r4)] Suppose that each question is supported on at most one site. Take a record for the questions at each site, as effects on the space of this site, and carry out these measurements together. The errors do not change. So in Theorem~\ref{thm:one}(a) and~(c) it is enough to treat finite families of effects on one space $\C^n$ with $n\le d$.
\end{itemize}

\subsection*{Cuts}
\begin{lemma}\label{lem:syl}
Let $H$ and $A$ be Hermitian operators on two spaces and $T$ a linear map from the space of $A$ to the space of $H$. Let $Q_1$ and $Q_2$ be orthogonal projections that commute with $H$ and with $A$, respectively. Suppose that there are $\alpha\in\R$ and $\gamma>0$ with $\ip w{Hw}\ge\alpha+\gamma$ and $\ip v{Av}\le\alpha$ for all unit vectors $w\in\ran Q_1$ and $v\in\ran Q_2$, or with $\ip w{Hw}\le\alpha$ and $\ip v{Av}\ge\alpha+\gamma$ for all such $w,v$. Then $\gamma\norm{Q_1TQ_2}\le\norm{HT-TA}$.
\end{lemma}
\begin{proof}
Let $S=Q_1TQ_2$. If $S=0$, there is nothing to prove. Otherwise let $\sigma=\norm S>0$. There is a unit vector $v$ with $S^*Sv=\sigma^2v$. Then $v\in\ran Q_2$, and $w=Sv/\sigma$ is a unit vector in $\ran Q_1$ with $S^*w=\sigma v$. So $\ip w{(HS-SA)v}=\sigma\ip w{Hw}-\sigma\ip v{Av}$ has modulus at least $\sigma\gamma$. Finally $HS-SA=Q_1(HT-TA)Q_2$.
\end{proof}

For Hermitian $H$ and $\mu\in\R$ let $\chi_\mu(H)$ be the spectral projection of $H$ for the eigenvalues greater than $\mu$.

\begin{lemma}\label{lem:cut}
Let $H,A,T$ be as in Lemma~\ref{lem:syl}, and let $g>0$.
\begin{enumerate}
\item[(a)] If $A$ has no eigenvalue in $(\mu-g/2,\mu+g/2)$, then $\norm{\chi_\mu(H)T-T\chi_\mu(A)}\le\frac2g\norm{HT-TA}$. In particular $\norm{[\chi_\mu(A),B]}\le\frac2g\norm{[A,B]}$ for every operator $B$.
\item[(b)] If $A$ has no eigenvalue in $(\alpha,\alpha+g)$ and $Q=\chi_\alpha(A)$, then $\norm{QB(1-Q)}\le\frac1g\norm{[A,B]}$ for every operator $B$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) With $Q=\chi_\mu(H)$ and $Q'=\chi_\mu(A)$ we have $QT-TQ'=QT(1-Q')-(1-Q)TQ'$. By Lemma~\ref{lem:syl} with $\gamma=g/2$ each of the two terms has norm at most $\frac2g\norm{HT-TA}$. Their ranges are orthogonal, and so are the orthogonal complements of their kernels. So the norm of the difference is the larger of the two norms. (b) is Lemma~\ref{lem:syl} with $H=A$ and $T=B$.
\end{proof}

Let $A$ be an effect with the distinct eigenvalues $x_0<\dots<x_m$. Then
\begin{equation}\label{eq:dec}
A=x_0+\sum_{r=1}^m\gamma_rQ_r,\qquad \gamma_r=x_r-x_{r-1}>0,\qquad Q_r=\chi_{\mu_r}(A),\qquad \mu_r=\tfrac12(x_{r-1}+x_r),
\end{equation}
and $x_0+\sum_r\gamma_r=x_m\le1$. We call this the \emph{cut decomposition} of $A$, and $\gamma_r$ the \emph{gap} of the cut $Q_r$. Lemma~\ref{lem:cut}(a) applies to $A$ and $\mu_r$ with $g=\gamma_r$.

\subsection*{Two blocks}
\begin{lemma}\label{lem:block}
Let $Q\ne0,1$ be a projection and $(P_i)$ a finite family of effects with $\norm{[P_i,P_j]}\le h$ and $\norm{QP_i(1-Q)}\le e$ for all $i,j$. Then the compressions of the $P_i$ to $\ran Q$ are effects with commutators of norm at most $h+2e^2$, and the same holds for $\ran(1-Q)$. If these two families have records with errors at most $c_1$ and $c_2$, then $(P_i)$ has a record with error at most $\max(c_1,c_2)+e$. The error is also at most $c$ whenever $c\ge\max(c_1,c_2)$ and $(c-c_1)(c-c_2)\ge e^2$.
\end{lemma}
\begin{proof}
The first claim follows from
\[
[QPQ,QP'Q]=Q[P,P']Q-QP(1-Q)P'Q+QP'(1-Q)PQ .
\]
For the second, measure $Q$ and then use the record of the block that was found. If $R_i$ is the realized effect and $\xi$ a unit vector with $\norm{Q\xi}=x$ and $\norm{(1-Q)\xi}=y$, then $|\ip\xi{(P_i-R_i)\xi}|\le c_1x^2+2exy+c_2y^2$. This is at most $\max(c_1,c_2)+e$, since $2xy\le1$. If $(c-c_1)(c-c_2)\ge e^2$, then $2exy\le(c-c_1)x^2+(c-c_2)y^2$, and the sum is at most $c$.
\end{proof}

The first claim, with the same proof, also holds for Hermitian operators in the place of effects.

\section{One qubit}\label{sec:qubit}

\subsection*{Notation}
Let $\sigma=(\sigma_1,\sigma_2,\sigma_3)$ be the Pauli matrices and $x\cdot\sigma=\sum_lx_l\sigma_l$ for $x\in\R^3$. Every Hermitian $2\times2$ matrix is $c+x\cdot\sigma$ with $c\in\R$ and $x\in\R^3$. Its eigenvalues are $c\pm|x|$. So it is an effect if and only if $|x|\le\min(c,1-c)$, and then $|x|\le\frac12$. We have $[x\cdot\sigma,y\cdot\sigma]=2i(x\times y)\cdot\sigma$, of norm $2|x\times y|$. For a unit vector $m\in S^2$ let $\Pi_m=\frac12(1+m\cdot\sigma)$. This is a projection of rank one, all such projections have this form, and $\Pi_{-m}=1-\Pi_m$.

In this section $(c_i+x_i\cdot\sigma)$ is a finite family of effects with commutators of norm at most $h$, where $h>0$. So $|x_i\times x_j|\le h/2$ for all $i,j$. Let $a=\max_i|x_i|$. If $a=0$ the constant answers $c_i$ are exact. Let $a>0$ and let $e$ be the direction of a longest $x_i$, so that
\begin{equation}\label{eq:cross}
|x_i\times e|\le\frac h{2a}\qquad\text{for all }i .
\end{equation}

\subsection*{Caps}
Let $dm$ be the uniform probability measure on $S^2$. For $s\in S^2$ and $0\le p\le1$ let
\[
\ca_s(p)=\{m\in S^2:s\cdot m\ge1-2p\}=\{m\in S^2:\tfrac12|m-s|\le\sqrt p\} .
\]
Since $s\cdot m$ is uniformly distributed on $[-1,1]$, this cap has measure $p$, and by symmetry $\int_{\ca_s(p)}m\,dm=\frac12\int_{1-2p}^1z\,dz\;s=p(1-p)s$. Hence
\begin{equation}\label{eq:cap}
\int_{\ca_s(p)}2\Pi_m\,dm=p+p(1-p)\,s\cdot\sigma .
\end{equation}

\begin{lemma}\label{lem:caps}
Let $K_1,\dots,K_r$ be caps and $y_1,\dots,y_r\ge0$, and let $w(m)$ be the largest $y_j$ with $m\in K_j$, or $0$ if there is none. If $\int w(m)\,2\Pi_m\,dm\le1$, then one record realizes all the operators $y_j\int_{K_j}2\Pi_m\,dm$.
\end{lemma}
\begin{proof}
Divide $S^2$ into the finitely many cells on which it is the same which caps contain $m$. Then $w$ has a constant value $w_b$ on each cell $b$. Take the outcomes $b$ with $M_b=w_b\int_b2\Pi_m\,dm$, and one more outcome with the operator $1-\sum_bM_b\ge0$. Question $j$ is answered with yes with probability $y_j/w_b$ if $b\subseteq K_j$ and $w_b>0$, and with no otherwise.
\end{proof}

\begin{lemma}\label{lem:root}
The family has a record with error at most $\frac12\sqrt h$ that realizes effects with the same scalar parts $c_i$.
\end{lemma}
\begin{proof}
(i) Measure along $e$, that is, $\Pi_e$ and $\Pi_{-e}$, and answer $c_i\pm x_i\cdot e\in[0,1]$. This realizes $c_i+(x_i\cdot e)\,e\cdot\sigma$, with error $|x_i\times e|\le h/(2a)$.

(ii) Use Lemma~\ref{lem:caps} with all weights $1$ and, for each $x_i\ne0$, the cap $\ca_{s_i}(c_i)$ with $s_i=x_i/|x_i|$. This is allowed since $w\le1$ and $\int2\Pi_m\,dm=1$. It realizes $c_i+c_i(1-c_i)\,s_i\cdot\sigma$, and by mixing with the answer $c_i$ also $c_i+\min(|x_i|,c_i(1-c_i))\,s_i\cdot\sigma$. Since $|x_i|\le c_i\le1-|x_i|$ we have $c_i(1-c_i)\ge|x_i|(1-|x_i|)$. So the error is at most $|x_i|^2\le a^2$.

Take the better of the two. The smaller of $h/(2a)$ and $a^2$ is at most $\sqrt{ah/2}\le\frac12\sqrt h$, because $a\le\frac12$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:one}(c)}
By (r3), (r4) and (r1) it is enough to show that the family has a record with error at most $3h$. If $a\ge\frac16$, this is true for the record (i) above. Let $a<\frac16$. Write $r_i=|x_i|$. If $r_i\le3h$, answer $c_i$, with error $r_i\le3h$. Call the other questions active. For these let
\[
s_i=\frac{x_i}{r_i},\qquad p_i=\frac{3h}{r_i}\in(0,1),\qquad y_i=\frac{r_i}{p_i}=\frac{r_i^2}{3h} .
\]
By~\eqref{eq:cap} the caps $\ca_{\pm s_i}(p_i)$ with weight $y_i$ give the operators
\[
T_i^\pm=r_i\pm(1-p_i)\,x_i\cdot\sigma .
\]
Suppose that one measurement realizes $T_i^+$ and $T_i^-$ for all active $i$. By (r2) it also realizes $1-T_i^-=(1-r_i)+(1-p_i)x_i\cdot\sigma$, and, since $r_i\le c_i\le1-r_i$, also $c_i+(1-p_i)x_i\cdot\sigma$. The error is $p_ir_i=3h$.

So by Lemma~\ref{lem:caps} we have to show that $\int w\,2\Pi_m\,dm\le1$, where $w(m)$ is the largest $y_i$ of an active $i$ with $m\in\ca_{s_i}(p_i)\cup\ca_{-s_i}(p_i)$. Let $\xi$ be a unit vector in $\C^2$. Then $d\nu=2\ip\xi{\Pi_m\xi}\,dm$ is a probability measure, and we show that $\int w\,d\nu\le1$.

Let $u>0$ and suppose that $w(m)>u^2/(3h)$. Then there are an active $i$ with $r_i>u$ and a sign such that $\frac12|m\mp s_i|\le\sqrt{p_i}\le\sqrt{3h/u}$. Let $\theta\in[0,\pi/2]$ be the angle between the line of $s_i$ and the line of $e$. By~\eqref{eq:cross}, $\sin\theta\le h/(2ar_i)\le h/(2au)$. One of the two vectors $\pm e$ has distance $2\sin(\theta/2)$ from $\pm s_i$, and $\sin(\theta/2)\le\sin\theta/\sqrt2$. Hence one of the numbers $\frac12|m-e|$ and $\frac12|m+e|$ is at most
\[
\sqrt{P_u}:=\sqrt{\frac{3h}u}+\frac h{2\sqrt2\,au} .
\]
If $P_u\le1$, then $m\in\ca_e(P_u)\cup\ca_{-e}(P_u)$, and by~\eqref{eq:cap} the sum of the two integrals of $2\Pi_m$ is $2P_u$. So $\nu(w>u^2/(3h))\le2P_u$, and this is trivial if $P_u>1$.

Let $b=\sqrt{h/2}$, so that $b^2/(3h)=\frac16$. Then
\[
\int w\,d\nu=\int_0^\infty\nu(w>y)\,dy\le\frac16+\int_{1/6}^\infty\nu(w>y)\,dy .
\]
Since $w\le a^2/(3h)$, the last integral is $0$ if $a\le b$. Let $a>b$. With $y=u^2/(3h)$ and $dy=2u\,du/(3h)$ it is at most $\frac4{3h}\int_b^auP_u\,du$. Here
\[
uP_u=3h+\frac{\sqrt{3h}\,h}{\sqrt2\,a}\,u^{-1/2}+\frac{h^2}{8a^2}\,u^{-1} .
\]
Let $z=b/a\in(0,1)$. Since $h=2b^2$, we get
\[
\frac4{3h}\int_b^auP_u\,du=4a(1-z)+\frac{8\sqrt{3a}}3\,z(1-\sqrt z)+\frac{z^2}3\log\frac1z .
\]
Since $a<\frac16$, the first term is at most $\frac23(1-z)$, and the second is at most $2z(1-\sqrt z)$, because $\sqrt{3a}<1/\sqrt2$ and $8\le6\sqrt2$. Since $\log(1/z)\le1/z-1$, the third is at most $\frac13(z-z^2)$. Together, with $x=\sqrt z$,
\[
\int w\,d\nu\le\frac13\Bigl(\frac52+5x^2-6x^3-x^4\Bigr)=\frac{47}{48}-\frac{(2x-1)^2(4x^2+28x+7)}{48} .
\]
So $\int w\,d\nu<1$.\qed

\section{Pairs of qubits: the upper bound}\label{sec:pairs}

We prove Theorem~\ref{thm:qubits}(a). It is enough to find one record with error at most $4/9$ and one with error at most $2\sqrt\delta$. Sites of dimension $1$ can be removed, so all sites are qubits. By (r1) and (r3) we can leave out questions that are numbers and assume that $\delta>0$. For each question $i$ we fix a set $E_i$ of one or two qubits on which $P_i$ is supported.

\subsection*{Error \texorpdfstring{$4/9$}{4/9}}
This part is close to known facts about random Pauli measurements. The operators $3\Pi-1$ below are the one-qubit classical shadows of Huang, Kueng and Preskill~\cite[Eq.~(S44)]{HKP20}. Zhu and Hayashi~\cite[Proposition~2]{ZH19} use complete sets of mutually unbiased bases, for qubits these three axes, to verify maximally entangled states. Bluhm and Nechita~\cite[Corollary~7.4]{BN18} show that, for any number of effects $P_i$ on a single space of dimension $d$, the effects $\frac1{2d}P_i+(1-\frac1{2d})\frac12$ have an exact record.

Measure each qubit $v$ along one of the three coordinate axes, chosen at random with probability $\frac13$ and independently. Let $\Pi_{(v)}$ be the projection that is found. For every $2\times2$ matrix $A$ the sum of $\frac13\Pi\tr((3\Pi-1)A)$ over the six projections $\Pi=\frac12(1\pm\sigma_l)$ is $A$, as one checks for $A=1,\sigma_1,\sigma_2,\sigma_3$. For a question $P_i$ with $E=E_i$ let $Y=2P_i-1$, as an operator on the qubits of $E$, and $g=\tr\bigl(Y\bigotimes_{v\in E}(3\Pi_{(v)}-1)\bigr)$. Since $3\Pi-1$ has the eigenvalues $2$ and $-1$, its trace norm is $3$, and $|g|\le3^{|E|}\le9$. So $\frac12+\frac1{18}g\in[0,1]$ is an admissible answer. It realizes $\frac12+\frac1{18}Y$. Since $P_i=\frac12+\frac12Y$, the error is $\frac49\norm Y\le\frac49$.

\subsection*{Effects on a single pair}
\begin{lemma}\label{lem:four}
Every finite family of effects on $\C^4$ with commutators of norm at most $h$, $h>0$, has a record with error at most $2\sqrt h$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:root} gives the error $\frac12\sqrt h$ on $\C^2$, and on $\C^1$ there is none. If all members of a family have a difference of at most $2c$ between the largest and the smallest eigenvalue, the midpoints of their spectra are constant answers with error at most $c$.

\emph{On $\C^3$ the error is at most $1.3\sqrt h$.} If all consecutive eigenvalues of all members differ by at most $1.3\sqrt h$, use midpoints. Otherwise cut a member at a larger gap. By Lemma~\ref{lem:cut}(b) the off-diagonal blocks are bounded by $e$ with $e^2\le h/1.69$. By Lemma~\ref{lem:block} the blocks, of sizes $1$ and $2$, have commutators of norm at most $(1+2/1.69)h$ and records with errors $0$ and at most $\frac12\sqrt{1+2/1.69}\sqrt h\le0.74\sqrt h$. Since $1.3(1.3-0.74)=0.728\ge1/1.69$, the last criterion in Lemma~\ref{lem:block} gives the error $1.3\sqrt h$.

\emph{On $\C^4$} let $\lambda_1\ge\lambda_2\ge\lambda_3\ge\lambda_4$ be the eigenvalues of a member, with multiplicity. (i) If some member has $\lambda_2-\lambda_3>\frac{14}{15}\sqrt h$, cut it there. Then $e\le\frac{15}{14}\sqrt h$, the blocks have size $2$ and commutators of norm at most $(1+2\cdot\frac{225}{196})h\le3.296h$, and the error is at most $(\frac12\sqrt{3.296}+\frac{15}{14})\sqrt h<1.99\sqrt h$. (ii) If some member has $\lambda_1-\lambda_2>\frac{23}{15}\sqrt h$ or $\lambda_3-\lambda_4>\frac{23}{15}\sqrt h$, cut it there. Then $e^2\le\frac{225}{529}h\le0.4254h$, and the commutators of the blocks have norm at most $1.851h$. The blocks have sizes $1$ and $3$ and errors $0$ and at most $1.3\sqrt{1.851}\sqrt h\le1.769\sqrt h$. Since $2(2-1.769)=0.462\ge0.4254$, the error is at most $2\sqrt h$. (iii) Otherwise $\lambda_1-\lambda_4\le(\frac{23}{15}+\frac{14}{15}+\frac{23}{15})\sqrt h=4\sqrt h$ for all members, and midpoints have error at most $2\sqrt h$.
\end{proof}

\subsection*{Sizes and deleted parts}
From now on let $s=\sqrt\delta$. Let $\cE$ be the set of the supports $E_i$. The \emph{questions of} $E\in\cE$ are the $P_i$ with $E_i=E$. Two different supports that contain the qubit $v$ have only $v$ in common.

Let $P$ be a question of $E$ and $v\in E$. If $E=\{v,w\}$, a \emph{slice} of $P$ at $v$ is an operator $\ip\varphi{P\varphi}$ on the qubit $v$, where $\varphi$ is a unit vector of the qubit $w$. If $E=\{v\}$, the only slice is $P$. Slices are effects $c+x\cdot\sigma$. The \emph{size} $a_E(v)$ is the largest value of $|x|/s$ over all slices at $v$ of questions of $E$. If $a_E(v)>0$, the vector $x/|x|$ of a slice with this largest value is the \emph{direction} of $E$ at $v$. If there are several, we choose one.

For $n\in S^2$ and an operator $P$ let
\[
D_nP=\tfrac12\bigl(P+(n\cdot\sigma)P(n\cdot\sigma)\bigr)=\Pi_nP\Pi_n+\Pi_{-n}P\Pi_{-n},\qquad O_nP=P-D_nP,
\]
where $n\cdot\sigma$ and $\Pi_{\pm n}$ act on the qubit $v$. The operator $O_nP$ is the part of $P$ that is deleted if $v$ is measured along $n$. Neither map increases norms. With $U=n\cdot\sigma$ we have $O_nP=\frac12[P,U]U$, so $\norm{O_nP}=\frac12\norm{[n\cdot\sigma,P]}$.

\begin{lemma}\label{lem:del}
Let $P$ be a question of $E\in\cE$, $v\in E$ and $n\in S^2$.
\begin{enumerate}
\item[(a)] Let $f_1,f_2,f_3$ be an orthonormal basis of $\R^3$ and write $P=1\otimes B+\sum_l(f_l\cdot\sigma)\otimes H_l$, where the first factor is the qubit $v$. Then $\norm{H_l}\le a_E(v)s$, and $\norm{O_nP}\le2a_E(v)s$.
\item[(b)] Let $E'\in\cE$ be another support that contains $v$, of size $a_{E'}(v)>0$ and with direction $n'$ at $v$. Then $\norm{O_{n'}P}\le s/(2a_{E'}(v))$. If also $a_E(v)>0$ and $n$ is the direction of $E$ at $v$, then $\norm{O_nP}\le s/a_{E'}(v)$.
\item[(c)] If $P'$ is a slice of $P$ at $v$ or an average of such slices, then $\norm{O_nP'}\le\min(a_E(v)s,\norm{O_nP})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The slice for $\varphi$ has the vector $x=\sum_l\ip\varphi{H_l\varphi}f_l$. So $|\ip\varphi{H_l\varphi}|\le a_E(v)s$ for all $\varphi$. For the second claim choose the basis with $f_3=n$. Then $O_nP=(f_1\cdot\sigma)\otimes H_1+(f_2\cdot\sigma)\otimes H_2$, and each term has norm at most $a_E(v)s$.

(b) Let $c+a's\,n'\cdot\sigma$ with $a'=a_{E'}(v)$ be the slice of a question $P'$ of $E'$ that gives the direction. The other qubit of $E'$, if there is one, is not in $E$. So the commutator of this slice with $P$ is a slice of $[P',P]$, and $a's\norm{[n'\cdot\sigma,P]}\le\delta=s^2$. This is the first claim. In the same way, if $a=a_E(v)$, slicing both questions gives $2aa's^2|n\times n'|\le\delta$, so $|n\times n'|\le1/(2aa')$. Now write $P=O_{n'}P+D_{n'}P$. The first part has norm at most $s/(2a')$, also after $O_n$. By (a) with $f_3=n'$ we have $D_{n'}P=1\otimes B+(n'\cdot\sigma)\otimes H_3$ with $\norm{H_3}\le as$. So $O_nD_{n'}P=((n'-(n\cdot n')n)\cdot\sigma)\otimes H_3$ has norm $|n\times n'|\norm{H_3}\le s/(2a')$.

(c) $O_n$ commutes with slicing at the other qubit, and $\norm{O_n(c+x\cdot\sigma)}=|x\times n|\le|x|$.
\end{proof}

\subsection*{The choice at each qubit}
Let $v$ be a qubit in at least one support. Let $E^{(1)}$ and $E^{(2)}$ be supports with the largest and the second largest size at $v$, and let $a\ge b$ be these sizes. If there is only one support, let $b=0$.
\begin{itemize}
\item If $b<\frac12$, the qubit $v$ is \emph{reserved} for $E^{(1)}$. For all other supports that contain $v$ it is \emph{erased}. Their size at $v$ is less than $\frac12$.
\item If $b\ge\frac12$, the qubit $v$ is \emph{public}. Let $n$ and $m$ be the directions of $E^{(1)}$ and $E^{(2)}$ at $v$, and let $t=1/(2a)$ and $u=1/(2b)$, so that $t\le u\le1$. The qubit will be measured along a random axis: if $t<\frac12$, always along $m$, and if $t\ge\frac12$, along $n$ with probability
\[
\beta(u,t)=\tfrac12+\tfrac23(t^2-u^2)\in[0,1]
\]
and along $m$ otherwise. The choices at different qubits are independent.
\end{itemize}

Let $v$ be public. For a support $E\ni v$ and each of the two axes, Lemma~\ref{lem:del} gives numbers $f$ and $l$ such that the deleted part at $v$ has norm at most $fs$ for every question of $E$ and at most $ls$ for every slice at $v$ and every average of slices:
\begin{center}
\begin{tabular}{lll}
& axis $n$ & axis $m$\\
$E^{(1)}$ & $f=\min(2a,1/b)$, \ $l=\min(a,f)$\quad & $f=1/(2b)$, \ $l=\min(a,f)$\\
$E^{(2)}$ & $f=1/(2a)$, \ $l=\min(b,f)$ & $f=\min(2b,1/a)$, \ $l=\min(b,f)$\\
others & $f=l=1/(2a)$ & $f=l=1/(2b)$
\end{tabular}
\end{center}
So $f$ and $l$ are random variables that depend on the axis. Let $\Phi(f)=f+\sqrt{\frac14+\frac12f^2}$. This function is increasing for $f\ge0$.

\begin{lemma}\label{lem:coin}
For every support that contains the public qubit $v$ we have $\E\,\Phi(f)\le2$, $\E(f+l)\le2$ and $\E\,l\le1$.
\end{lemma}
\begin{proof}
Always $l\le f$, and $\Phi(1)=1+\frac12\sqrt3<2$. So the claim is clear if $f\le1$ for every axis that is used. This is the case for the other supports, since $\frac1{2a}\le\frac1{2b}\le1$. If $t<\frac12$, only the axis $m$ is used, and $f\le1$ holds for $E^{(1)}$ with $f=u$ and for $E^{(2)}$ with $f\le1/a=2t$.

Let $t\ge\frac12$. Then $t,u\in[\frac12,1]$ and $a=\frac1{2t}\in[\frac12,1]$. For $E^{(1)}$ we have $f=\min(2u,2a)$, $l=a$ with probability $\beta=\beta(u,t)$, and $f=u$, $l=\min(a,u)$ with probability $1-\beta$. Since $1-\beta(u,t)=\beta(t,u)$, the case of $E^{(2)}$ is the same with $t$ and $u$ exchanged. So it is enough to prove the three bounds for $E^{(1)}$ and all $t,u\in[\frac12,1]$, without using $t\le u$.

\emph{The bound for $l$.} We have $l\le a\le1$.

\emph{The bound for $f+l$.} Here $\beta=\frac12+\frac1{6a^2}-\frac23u^2$. If $a\ge u$, then
\[
\E(f+l)=2u+\beta a=2u+\tfrac12a+\tfrac1{6a}-\tfrac23u^2a .
\]
This is convex in $a$, so it is enough to take $a=1$ and $a=u$. For $a=1$ we have $2-\E(f+l)=\frac23(1-u)(2-u)\ge0$. For $a=u$ we have $6u\,(2-\E(f+l))=(1-u)(-4u^3-4u^2+11u-1)$. The polynomial $4u^3+4u^2-11u+1$ is convex on $[\frac12,1]$ with the values $-3$ and $-2$ at the end points, so it is negative. If $a\le u$, then
\[
\E(f+l)=3a\beta+(1-\beta)(u+a)=u+a+\beta(2a-u) .
\]
Its second derivative in $u$ is $4u-\frac83a\ge0$. So it is enough to take $u=a$, which is done, and $u=1$. There $\beta=(1-a^2)/(6a^2)$, and we need $(2a-1)(1-a^2)\le6a^2(1-a)$. This follows from $(2a-1)(1+a)\le6a^2$.

\emph{The bound for $\Phi$.} From $\sqrt y\le(y+c^2)/(2c)$ with $c=\frac65$ and with $c=\frac34$ we get $\Phi\le\Phi_1$ and $\Phi\le\Phi_2$ with
\[
\Phi_1(f)=f+\tfrac5{24}f^2+\tfrac{169}{240},\qquad \Phi_2(f)=f+\tfrac13f^2+\tfrac{13}{24} .
\]
Let $w=1/t=2a\in[1,2]$. We show that $F=\beta\Phi_1(f)+(1-\beta)\Phi_2(u)\le2$ for $f=\min(2u,w)$ and $\beta=\frac12+\frac23(w^{-2}-u^2)$. Let
\[
G(u)=\Phi_1(2u)-\Phi_2(u)=u+\tfrac12u^2+\tfrac{13}{80}>0 .
\]

If $2u\le w$, then $f=2u$. Decreasing $w$ to $2u$ increases $\beta$, and since $G(u)>0$ it increases $F$. So it is enough to treat $w\le2u$. Then $f=w$. For fixed $w$ consider $F$ as a function of $u\in[w/2,1]$. Since $\beta'=-\frac43u$, $\beta''=-\frac43$ and $\Phi_1(w)\le\Phi_1(2u)$,
\[
F''=\tfrac43\bigl(2u\Phi_2'(u)+\Phi_2(u)-\Phi_1(w)\bigr)+(1-\beta)\Phi_2''(u)\ge\tfrac43\bigl(2u\Phi_2'(u)-G(u)\bigr)=\tfrac43\bigl(u+\tfrac56u^2-\tfrac{13}{80}\bigr)>0 .
\]
So $F$ is convex in $u$, and only $u=w/2$ and $u=1$ are left.

Let $w=2u$ with $u\in[\frac12,1]$. Then $u^2\beta=\frac12u^2+\frac16-\frac23u^4$, and we need that
\[
D=u^2(2-F)=u^2\bigl(\tfrac{35}{24}-u-\tfrac13u^2\bigr)-\bigl(\tfrac12u^2+\tfrac16-\tfrac23u^4\bigr)\bigl(u+\tfrac12u^2+\tfrac{13}{80}\bigr)\ge0 .
\]
Expanding gives $480D=160u^6+320u^5-228u^4-720u^3+621u^2-80u-13$. With $u=\frac14(3+x)$, $|x|\le1$, this becomes
\[
61440\,D=619-454x+2727x^2+3492x^3+1161x^4+130x^5+5x^6 .
\]
For $x\ge0$ this is positive, since $454^2<4\cdot619\cdot2727$. For $x<0$ let $y=-x\in(0,1]$. Then $130y^5\le130y^4$, and the value is at least $619+y^2(2727-3492y+1031y^2)$. The last bracket is decreasing on $[0,1]$ and equal to $266$ at $y=1$. So $D>0$.

Let $u=1$. Then $\beta=(4-w^2)/(6w^2)$ and $\Phi_2(1)=\frac{15}8$. The claim $\beta\,(\Phi_1(w)-\frac{15}8)\le\frac18$ means that $180w^2-(4-w^2)(50w^2+240w-281)\ge0$. This polynomial is $50w^4+240w^3-301w^2-960w+1124$. With $w=\frac13(4+x)$, $-1\le x\le2$, it is
\[
\tfrac1{81}\bigl(2900-232x+10731x^2+1520x^3+50x^4\bigr)>0 ,
\]
since $2900-232x>0$ and $10731+1520x>0$.
\end{proof}

\subsection*{The record}
Each qubit is reserved for at most one support. For $E\in\cE$ let $R_E\subseteq E$ be the set of the qubits that are reserved for $E$. The sets $R_E$ are pairwise disjoint and contain no public qubit. The record is made in two steps.

First, for each public qubit $v$ choose the axis at random as above and measure $v$ along it. The result is a unit vector $m_v$, one of the two directions of the axis, and the projection $\Pi_{m_v}$.

Second, treat each support $E$ separately. Given the results at its public qubits, each question $P$ of $E$ is replaced by an effect $P'$ on the qubits of $R_E$: compress $P$ at each public qubit $v$ of $E$ to the vector with the projection $\Pi_{m_v}$, and take the normalized trace over each erased qubit of $E$. If $R_E$ is empty, $P'$ is a number, and it is the answer. Otherwise use a record for the family of these $P'$ on $R_E$, given by Lemma~\ref{lem:root} or Lemma~\ref{lem:four}.

All measurements in the second step act on disjoint sets of qubits, so they can be carried out together, and the whole is one measurement. Its operators are products of the probabilities of the axes, of the $\Pi_{m_v}$ and of the operators of the second step, on different qubits. Let $P$ be a question of $E$. When we sum over the results at all qubits outside $E$, the realized effect becomes
\begin{equation}\label{eq:real}
\sum\,(\text{probability of the axes})\ \bigotimes_{v}\Pi_{m_v}\otimes P'' ,
\end{equation}
where $v$ runs over the public qubits of $E$, the sum is over their axes and results, and $P''$ is the effect on $R_E$ that is realized for $P'$.

\subsection*{The error}
We show that for every $E\in\cE$ and every question $P$ of $E$ the operator~\eqref{eq:real} differs from $P$ by at most $2s$ in norm. This proves Theorem~\ref{thm:qubits}(a).

\emph{$E=\{v\}$.} If $v$ is reserved, the error is at most $s/2$ by Lemma~\ref{lem:root}. If $v$ is erased, $P=c+x\cdot\sigma$ with $|x|<s/2$ is replaced by $c$. If $v$ is public, the realized effect is the mean of $D_\kappa P$ over the random axis $\kappa$, and the error is at most $\E fs\le2s$.

Now let $E=\{v,w\}$.

\emph{Both qubits reserved for $E$.} The error is at most $2s$ by Lemma~\ref{lem:four} with $h=\delta$.

\emph{Both qubits public.} The realized effect is the mean of $D_\kappa D_\lambda P$, where $\kappa$ is the axis at $v$ and $\lambda$ the one at $w$. We have
\[
\norm{P-D_\kappa D_\lambda P}\le\norm{O_\kappa P}+\norm{O_\lambda D_\kappa P}\le(f_v+l_w)s ,
\]
because $D_\kappa P$ is block diagonal with two slices of $P$ at $w$ as blocks. In the same way the norm is at most $(f_w+l_v)s$. The mean of the average of these two bounds is $\frac12\E(f_v+l_v)s+\frac12\E(f_w+l_w)s\le2s$.

\emph{$v$ public, $w$ reserved for $E$.} Fix the axis at $v$ and a result. Then $P'$ is a diagonal block of $P$ with respect to this axis. The off-diagonal blocks have norm at most $fs$. So by Lemma~\ref{lem:block} the family of the $P'$ has commutators of norm at most $(1+2f^2)\delta$, and by Lemma~\ref{lem:root} its record has error at most $\frac12\sqrt{1+2f^2}\,s=\sqrt{\frac14+\frac12f^2}\,s$. Together with the deleted part, the error for this axis is at most $\Phi(f)s$. The mean over the axis is at most $2s$.

\emph{$v$ erased.} Write $P=1\otimes B+K$ with $K=\sum_l\sigma_l\otimes H_l$, where the first factor is $v$. Then $B$ is the normalized trace of $P$ over $v$, and it is an average of slices of $P$ at $w$. The realized effect is $1\otimes B'$ for an operator $B'$ at $w$. We claim that
\begin{equation}\label{eq:er}
\tr(B'-B)=0\qquad\text{and}\qquad\norm{B'-B}\le qs\quad\text{with }q\le1 .
\end{equation}
\begin{itemize}
\item If $w$ is reserved for $E$, let $\tilde P=1\otimes\tilde B+\sum_l\sigma_l\otimes\tilde H_l$ be another question of $E$. The normalized trace of $[P,\tilde P]$ over $v$ is $[B,\tilde B]+\sum_l[H_l,\tilde H_l]$. By Lemma~\ref{lem:del}(a) $\norm{H_l},\norm{\tilde H_l}\le\frac12s$. So the effects $B$ have commutators of norm at most $\delta+3\cdot\frac12\delta=\frac52\delta$. By Lemma~\ref{lem:root}, \eqref{eq:er} holds with $q=\frac12\sqrt{5/2}<1$.
\item If $w$ is erased, $B'=\frac12\tr B$, and $q=\frac12$ since $a_E(w)<\frac12$.
\item If $w$ is public, $B'$ is the mean of $D_\lambda B$ over the axis $\lambda$ at $w$. So $B'-B$ has trace zero and norm at most $\E\,l_ws\le s$.
\end{itemize}
Let $\Delta=B'-B$. We show that $K-1\otimes\Delta$ has norm at most $(\frac12+\sqrt2)s<2s$. Let $\xi$ be a unit vector. By the Schmidt decomposition $\xi=\sqrt p\,\alpha_0\otimes e_0+\sqrt{1-p}\,\alpha_1\otimes e_1$ with orthonormal bases $(\alpha_0,\alpha_1)$ and $(e_0,e_1)$ and $0\le p\le1$. Choose an orthonormal basis $f_1,f_2,f_3$ of $\R^3$ such that $\alpha_0$ and $\alpha_1$ are eigenvectors of $f_3\cdot\sigma$ with the eigenvalues $1$ and $-1$, and write $K=\sum_l(f_l\cdot\sigma)\otimes H_l$ with the operators $H_l$ that belong to this basis. By Lemma~\ref{lem:del}(a), $\norm{H_l}\le\frac12s$. Now $f_1\cdot\sigma$ and $f_2\cdot\sigma$ have zero diagonal and entries of modulus $1$ off the diagonal in the basis $(\alpha_0,\alpha_1)$. So
\[
|\ip{\alpha_j\otimes e_j}{K\,\alpha_j\otimes e_j}|=|\ip{e_j}{H_3e_j}|\le\tfrac12s,\qquad |\ip{\alpha_0\otimes e_0}{K\,\alpha_1\otimes e_1}|\le\norm{H_1}+\norm{H_2}\le s .
\]
Since $\tr\Delta=0$, $\ip\xi{(1\otimes\Delta)\xi}=(2p-1)\ip{e_0}{\Delta e_0}$. Together
\[
|\ip\xi{(K-1\otimes\Delta)\xi}|\le\tfrac12s+\bigl(2\sqrt{p(1-p)}+|2p-1|\,q\bigr)s\le\bigl(\tfrac12+\sqrt{1+q^2}\bigr)s ,
\]
by the Cauchy--Schwarz inequality and $4p(1-p)+(2p-1)^2=1$.

Up to exchanging $v$ and $w$ these are all cases.\qed

\section{Pairs of qubits: commuting effects}\label{sec:comm}

We prove Theorem~\ref{thm:qubits}(c). First we treat one small space.

\begin{lemma}\label{lem:small}
Let $c_1=0$, $c_2=1/\sqrt2$, $c_3=2$ and $c_4=3$. Let $1\le r\le4$ and $h\ge0$, and let $(P_i)$ be a finite family of effects on $\C^r$ with commutators of norm at most $h$. There are effects $P_i'$ that commute pairwise such that $\norm{P_i-P_i'}\le c_r\sqrt h$ and the eigenvalues of $P_i'$ lie between the smallest and the largest eigenvalue of $P_i$. The $P_i'$ lie in the algebra generated by $1$ and all $P_j$.
\end{lemma}
\begin{proof}
If $r=1$ or $h=0$, take $P_i'=P_i$. Let $r\ge2$ and $h>0$. We use induction on $r$. Let $t_2=\sqrt2$ and $t_3=t_4=2$. If all consecutive eigenvalues of all members differ by at most $t_r\sqrt h$, let $P_i'$ be the midpoint of the spectrum of $P_i$. The error is at most $\frac12(r-1)t_r\sqrt h=c_r\sqrt h$. Otherwise cut a member at a larger gap. By Lemma~\ref{lem:cut}(b) the off-diagonal blocks of all members have norm at most $\sqrt h/t_r$. So by Lemma~\ref{lem:block} the diagonal blocks have commutators of norm at most $(1+2/t_r^2)h$. Delete the off-diagonal blocks and apply the induction hypothesis to the family in each of the two diagonal blocks. The new effects are block diagonal and commute pairwise. Since $c_1\le c_2\le c_3$, their error is at most
\[
\Bigl(\frac1{t_r}+c_{r-1}\sqrt{1+\frac2{t_r^2}}\,\Bigr)\sqrt h .
\]
The bracket is $1/\sqrt2$ for $r=2$, $\frac12+\frac12\sqrt3<2$ for $r=3$ and $\frac12+\sqrt6<3$ for $r=4$. Neither diagonal blocks nor midpoints have eigenvalues outside the given intervals, and the projections onto the blocks are spectral projections of operators that were already obtained.
\end{proof}

\subsection*{The uniform bound}
Let $(P_i)$ and $E_i$ be as in Theorem~\ref{thm:qubits}(c), and let $\delta>0$ be such that $\norm{[P_i,P_j]}\le\delta$ for all $i,j$. Let $s=\sqrt\delta$. We construct effects $A_i$ that commute pairwise such that $A_i$ is supported on $E_i$,
\begin{equation}\label{eq:unif}
\norm{P_i-A_i}\le3s ,
\end{equation}
and the eigenvalues of $A_i$ lie between the smallest and the largest eigenvalue of $P_i$. Questions that are numbers are not changed, and we leave them out, and also sites of dimension $1$. We use the supports, the sizes, the directions and the choice at each qubit from Section~\ref{sec:pairs}, with one change: a public qubit always gets the axis $m$, the direction of the support $E^{(2)}$ with the second largest size.

Let $P$ be a question of $E\in\cE$. At a qubit $v\in E$ that is erased for $E$ we replace $P$ by its normalized trace over $v$, times the identity at $v$. At a public qubit $v\in E$ we replace $P$ by $D_mP$. At a qubit that is reserved for $E$ we do nothing. These maps are averages of conjugations by unitary operators at $v$. So they do not increase norms, they do not move eigenvalues out of the interval of $P$, and maps at different qubits commute. Hence the change of $P$ by the maps at both qubits of $E$ is at most the sum of the changes of $P$ by each map alone. These are as follows.
\begin{itemize}
\item At an erased qubit $a_E(v)<\frac12$. In Lemma~\ref{lem:del}(a) the part $\sum_l(f_l\cdot\sigma)\otimes H_l$ is removed. Its norm is at most $3\cdot\frac12s=\frac32s$.
\item At a public qubit the change is $O_mP$. By the table in Section~\ref{sec:pairs} its norm is at most $s/(2b)\le s$ if $E\ne E^{(2)}$, and at most $\min(2b,1/a)s\le\min(2b,1/b)s\le\sqrt2\,s$ if $E=E^{(2)}$. The last bound is also in~\cite{ZC26}.
\end{itemize}
Let $\tilde P$ be the result. We obtain $A$ from it, separately for each support $E$.

\emph{No qubit of $E$ is reserved for $E$.} Take $A=\tilde P$. The change is at most $2\cdot\frac32s=3s$. All these $\tilde P$ are diagonal along the axis $m$ at the public qubits and act as the identity at the erased ones, so they commute.

\emph{All qubits of $E$ are reserved for $E$.} Then $\tilde P=P$. Lemma~\ref{lem:small} with $r=2$ or $r=4$ and $h=\delta$ gives commuting effects $A$ with error at most $3s$.

\emph{$E=\{v,w\}$, $v$ public, $w$ reserved for $E$.} Then $\tilde P=\Pi_m\otimes P_++\Pi_{-m}\otimes P_-$, where the first factor is $v$ and $P_\pm$ are the diagonal blocks of $P$. The off-diagonal blocks have norm at most $\sqrt2\,s$. So by Lemma~\ref{lem:block} the effects $P_+$ have commutators of norm at most $5\delta$, and so have the effects $P_-$. Apply Lemma~\ref{lem:small} with $r=2$ to each of these two families, and let $A$ be the operator with the new blocks. The total change is at most $(\sqrt2+\sqrt{5/2})s<3s$.

\emph{$E=\{v,w\}$, $v$ erased, $w$ reserved for $E$.} Then $\tilde P=1\otimes B$, where $B$ is the normalized trace of $P$ over $v$. As shown in Section~\ref{sec:pairs}, these effects $B$ have commutators of norm at most $\frac52\delta$. Lemma~\ref{lem:small} with $r=2$ gives commuting effects $B'$, and we take $A=1\otimes B'$. The total change is at most $(\frac32+\sqrt{5/4})s<3s$.

So~\eqref{eq:unif} holds, and the effects $A$ of one support commute. Two different supports have at most one qubit $v$ in common. If $v$ is public, the effects $A$ of both supports are diagonal at $v$ along the same axis. Otherwise $v$ is erased for at least one of the two supports, and the effects $A$ of this support act as the identity at $v$. In both cases they commute with those of the other support.

\subsection*{Individual bounds}
Let $\delta_i=\max_j\norm{[P_i,P_j]}$, and let the family be nonempty. Let $\kappa>0$, $r_i=\sqrt{\delta_i+\kappa}$ and $r=\min_ir_i$. The operators $\hat P_i=(r/r_i)P_i$ are effects, and
\[
\norm{[\hat P_i,\hat P_j]}\le r^2\,\frac{\min(\delta_i,\delta_j)}{r_ir_j}\le r^2 .
\]
So the uniform bound with $\delta=r^2$ gives effects $\hat A_i$ that commute pairwise, with $\hat A_i$ supported on $E_i$, $\norm{\hat P_i-\hat A_i}\le3r$ and $\hat A_i\le r/r_i$. The operators $A_i=(r_i/r)\hat A_i$ are commuting effects supported on $E_i$, and $\norm{P_i-A_i}\le3r_i=3\sqrt{\delta_i+\kappa}$. Such a family exists for every $\kappa>0$. The families of effects on $\cH$ form a compact set, and commuting, being supported on $E_i$ and these bounds are closed conditions. So for $\kappa\to0$ there is a limit point, and it has the properties in Theorem~\ref{thm:qubits}(c).\qed

\section{Pairs of qubits: the lower bound}\label{sec:star}

The proof of Theorem~\ref{thm:qubits}(b) uses questions on a star: all share the qubit $0$. That the sum of singlet projections on a star cannot be large is a form of the monogamy of entanglement and is known. The bound~\eqref{eq:star} below is, for equal weights, Lemma~5 of Anshu, Gosset and Morenz~\cite{AGM20}. That such a bound limits every record is an instance of the dual description of joint measurability, see Tendick, Kampermann and Bru{\ss}~\cite[Eq.~(34)]{TKB23}. For completeness we give a short proof of everything.

Let $S_j$ be the projection onto the singlet state of the qubits $0$ and $j$, $1\le j\le n$, and
\[
P_j=\tau S_j,\qquad \tau=\frac{2\sqrt\delta}{3^{1/4}} .
\]
Since $\delta\le\sqrt3/4$ we have $0<\tau\le1$. The integer $n\ge1$ is chosen at the end.

\emph{Products.} Each half of a singlet is completely mixed. So if $X$ acts on the qubits $0$ and $l\ne j$, then $S_jXS_j=S_j\otimes\frac12\tr_0X$. Since $\tr_0S_l=\frac12$, this gives
\begin{equation}\label{eq:sss}
S_jS_lS_j=\tfrac14S_j\qquad(j\ne l).
\end{equation}

\emph{Commutators.} Let $j\ne l$. The operator $[S_j,S_l]=S_jS_l(1-S_j)-(1-S_j)S_lS_j$ has the norm of $S_jS_l(1-S_j)$, because the two terms are, up to a sign, adjoint to each other and have orthogonal ranges and orthogonal supports. By~\eqref{eq:sss}, $S_jS_l(1-S_j)S_lS_j=\frac14S_j-\frac1{16}S_j=\frac3{16}S_j$. So $\norm{[S_j,S_l]}=\sqrt3/4$ and $\norm{[P_j,P_l]}=\tau^2\sqrt3/4=\delta$.

\emph{The star.} For a set $J$ of $m$ indices,
\begin{equation}\label{eq:star}
\sum_{j\in J}S_j\le\frac{m+1}2 .
\end{equation}
For the proof let $T$ be the map from the direct sum of $m$ copies of $\cH$ to $\cH$ with $T(\psi_j)_j=\sum_jS_j\psi_j$. Then $TT^*=\sum_{j\in J}S_j$, and $T^*T$ is the block matrix $(S_jS_l)_{j,l}$. Its diagonal blocks have norm $1$, and by~\eqref{eq:sss} the others have norm $\frac12$. So $\norm{TT^*}=\norm{T^*T}\le1+\frac12(m-1)$. For numbers $w_j\in[0,1]$ we conclude that
\begin{equation}\label{eq:weights}
\sum_{j=1}^nw_j(2S_j-1)\le1 .
\end{equation}
Indeed, for a unit vector $\psi$ the left side has the expectation $\sum_jw_j(2\ip\psi{S_j\psi}-1)$. This is not larger than the sum without weights over the $j$ with $2\ip\psi{S_j\psi}>1$, and by~\eqref{eq:star} that sum is at most $1$.

\emph{Records.} Let a record realize $R_j=\sum_zp_j(z)M_z$. Let $\operatorname{t}(X)=2^{-(n+1)}\tr X$. By~\eqref{eq:weights}, and since $\tr(KM)\le\tr(K'M)$ for $K\le K'$ and $M\ge0$,
\[
\sum_j\operatorname{t}\bigl((2S_j-1)R_j\bigr)=\sum_z\operatorname{t}\Bigl(\sum_jp_j(z)(2S_j-1)M_z\Bigr)\le\sum_z\operatorname{t}(M_z)=1 .
\]
Since $\operatorname{t}(S_j)=\frac14$, we have $\operatorname{t}((2S_j-1)P_j)=\tau\operatorname{t}(S_j)=\frac\tau4$. And $\norm{2S_j-1}=1$ implies $\operatorname{t}((2S_j-1)(P_j-R_j))\le\norm{P_j-R_j}$. So $\sum_j(\frac\tau4-\norm{P_j-R_j})\le1$. Hence there is a $j$ with
\[
\norm{P_j-R_j}\ge\frac\tau4-\frac1n=\frac{\sqrt\delta}{2\cdot3^{1/4}}-\frac1n .
\]
Choose $n\ge1/\eta$.\qed

The proof shows which length is enough: with $n=\lceil8/\tau\rceil$, which is of order $\delta^{-1/2}$, the error is at least $\tau/8$ at some question, half of the limiting value.

\section{One particle of any dimension}\label{sec:one}

\subsection*{The lower bound}
For $d=2$ the linear order of the lower bound in Theorem~\ref{thm:one}(b) already follows from pairs of projections, by a bound of Miyadera and Imai~\cite[Corollary~1]{MI08}. For all $d$ the exponent is contained in a theorem of Sekatski~\cite[Eq.~(16)]{Sek24}: for visibility $p>\frac12$ and efficiency $\zeta$, all projective measurements in dimension $d$ with this noise and loss are compatible if and only if $\zeta\le d(1-p)^{d-1}$. Suppose that records with error $\eps$ exist for all finite lists of questions $\tau Q$ with projections $Q$ of rank one. For an orthonormal basis choose one of its $d$ questions at random, and report its label if the answer is yes and a loss otherwise. Then averaging over rotations and compactness give such a compatible family with $\zeta\ge(\tau-\eps)/d$ and $\zeta(1-p)\le\eps$. So $\zeta^d\le d\,\eps^{d-1}$ if $p>\frac12$, and $\zeta\le2\eps$ otherwise. In both cases $\eps$ is at least a constant times $\tau^{d/(d-1)}$. Conversely, let $\zeta=\tau$ and $1-p=(\tau/d)^{1/(d-1)}$, with $\tau$ so small that $p>\frac12$. Then the compatible measurements realize $\tau(pQ+(1-p)/d)$ for all $Q$, with error less than $\tau(1-p)$, which is a constant times $\tau^{d/(d-1)}$. The commutators of the questions $\tau Q$ have norm at most $\tau^2/2$. So for the lists with $\tau=\sqrt{2\delta}$ the exponent in Theorem~\ref{thm:one}(a) also follows from~\cite{Sek24}. Another derivation of the lower bound starts from Appendix~C of Nguyen and G\"uhne~\cite{NG20}. We give a direct proof that uses finitely many questions.

\begin{proof}[Proof of Theorem~\ref{thm:one}(b)]
Let $\tau=\sqrt{2\delta}\in(0,1]$ and let $n$ be the least positive integer with $n^{2d-2}\ge2d/\tau$. Since $2d/\tau\ge1$, $n\le2(2d/\tau)^{1/(2d-2)}$. Let $G$ be the set of the vectors $u\in\C^{d-1}$ for which the real and the imaginary part of every coordinate is in $\{0,\frac1n,\dots,\frac{n-1}n\}$. It has $L=n^{2d-2}\ge2d/\tau$ elements. For $u\in G$ let $Q_u$ be the projection onto the line of $x_u=(1,u)\in\C^d$. The list consists of the questions $\tau Q_u$.

\emph{Commutators.} For projections $Q,Q'$ let $y=QQ'Q$, so $0\le y\le1$. Then $[Q,Q']=QQ'(1-Q)-(1-Q)Q'Q$ has the norm of $QQ'(1-Q)$, and $QQ'(1-Q)Q'Q=y-y^2\le\frac14$. So the commutators of the $\tau Q_u$ have norm at most $\frac12\tau^2=\delta$.

\emph{Separation.} For projections $Q$, $Q'$ of rank one onto the lines of unit vectors $\varphi$ and $\psi$ let $\dist(Q,Q')=\norm{Q-Q'}=(1-|\ip\varphi\psi|^2)^{1/2}$. Since $\norm{x_u}^2\le2d-1$, for $u\ne u'$
\[
\dist(Q_u,Q_{u'})^2=\frac{\norm{x_u}^2\norm{x_{u'}}^2-|\ip{x_u}{x_{u'}}|^2}{\norm{x_u}^2\norm{x_{u'}}^2}\ge\frac{\norm{u-u'}^2}{4d^2}\ge\frac1{(2dn)^2} .
\]
Here we used Lagrange's identity: with $x=x_u$ and $y=x_{u'}$, the numerator is the sum of $|x_ly_m-x_my_l|^2$ over all pairs $l<m$ of coordinates. We kept only the pairs that contain the first coordinate, which is $1$ for both vectors. Let $r=1/(4dn)$. By the triangle inequality, for each unit vector $\varphi$ there is at most one $u\in G$ with $\norm{(1-Q_u)\varphi}<r$. For all others $\norm{Q_u\varphi}^2\le1\le r^{-2}\norm{(1-Q_u)\varphi}^2$. Hence, for all numbers $w_u\in[0,1]$,
\[
\sum_{u\in G}w_u\bigl(Q_u-r^{-2}(1-Q_u)\bigr)\le1 .
\]

\emph{Records.} Let a record realize $R_u$ with errors $\eps_u=\norm{\tau Q_u-R_u}$. As in Section~\ref{sec:star}, multiplying the last inequality for $w_u=p_u(z)$ with $M_z$, taking the trace and summing over $z$ gives
\[
\sum_{u\in G}\tr\bigl((Q_u-r^{-2}(1-Q_u))R_u\bigr)\le d .
\]
Here $\tr(Q_uR_u)\ge\tau-\eps_u$ and $\tr((1-Q_u)R_u)\le(d-1)\eps_u$. So the sum over $u$ of $\tau-\eps_u(1+(d-1)r^{-2})$ is at most $d\le\frac12L\tau$. Hence for some $u$
\[
\eps_u\ge\frac{\tau/2}{1+(d-1)r^{-2}}\ge\frac{\tau r^2}{2d}\ge\frac\tau{2d(8d)^2}\Bigl(\frac\tau{2d}\Bigr)^{1/(d-1)} ,
\]
where we used $r\le1$ and $n\le2(2d/\tau)^{1/(2d-2)}$. The right side is a positive constant times $\tau^{d/(d-1)}=(2\delta)^{d/(2d-2)}$.
\end{proof}

\subsection*{The upper bound}
For $n\ge2$ let $\kappa_n=\frac n{2n-2}$. This decreases in $n$, and $\frac12<\kappa_n\le1$. We show by induction on $n$ that there is a constant $C_n$ such that, for every $h>0$, every finite family of effects on $\C^n$ with commutators of norm at most $h$ has a record with error at most $C_nh^{\kappa_n}$. For $2\le n\le d$ and $h\le1$ we have $h^{\kappa_n}\le h^{\kappa_d}$. So with (r3), (r4) and, for $h>1$, (r1) this proves Theorem~\ref{thm:one}(a). On $\C^1$ there is no error, and $n=2$ is Section~\ref{sec:qubit}. Let $n\ge3$. By (r1) we can assume that $h\le1$. In this section $C$ stands for constants that depend only on $n$ and may change from line to line. The \emph{spread} of a Hermitian matrix is the difference between its largest and its smallest eigenvalue.

\begin{lemma}\label{lem:basis}
For every $n\ge1$ there is a constant $L_n$ such that every finite family of Hermitian $n\times n$ matrices with commutators of norm at most $h$ has an orthonormal basis of $\C^n$ in which all off-diagonal entries of all members have modulus at most $L_n\sqrt h$.
\end{lemma}
\begin{proof}
Induction on $n$. The case $n=1$ is clear. If all members have spread at most $n\sqrt h$, every basis works with the constant $n$, since an off-diagonal entry of $A$ does not change if a number is subtracted from $A$. Otherwise some member has two consecutive eigenvalues with a gap larger than $\sqrt h$. Cut it there. By Lemma~\ref{lem:cut}(b) the off-diagonal blocks of all members have norm at most $\sqrt h$. By Lemma~\ref{lem:block} the diagonal blocks have commutators of norm at most $3h$, and the induction hypothesis gives bases for them. So $L_n=\max(n,\sqrt3L_1,\dots,\sqrt3L_{n-1})$ works.
\end{proof}

\begin{lemma}\label{lem:pivot}
Let $A\ge0$ be an $n\times n$ matrix with off-diagonal entries of modulus at most $\omega$. Let $(e_i)$ be the standard basis. Then $A=\sum_{i=1}^np_i\proj{e_i+u^i}$ with $0\le p_i\le\norm A$ and vectors $u^i\perp e_i$ whose coordinates satisfy $|u^i_l|\le1$ and $p_i|u^i_l|\le2^{n-1}\omega$.
\end{lemma}
\begin{proof}
Let $p=A_{ii}$ be the largest diagonal entry. If $p=0$, then $A=0$. Otherwise let $u_l=A_{li}/p$ for $l\ne i$. Since $|A_{li}|^2\le A_{ll}A_{ii}\le p^2$, we have $|u_l|\le1$. The matrix $A'=A-p\proj{e_i+u}$ has the entries $A_{lm}-A_{li}A_{im}/p$. Its row and column $i$ vanish. It is positive semidefinite by the Cauchy--Schwarz inequality for the form of $A$, its diagonal entries are not larger than those of $A$, and for $l\ne m$ with $l,m\ne i$ its entry has modulus at most $|A_{lm}|+|A_{li}|\le2\omega$. Repeat this with $A'$. After at most $n$ steps nothing is left, each $i$ is used at most once, and $\omega$ was doubled at most $n-1$ times. For unused $i$ let $p_i=0$ and $u^i=0$.
\end{proof}

\emph{Claim for small spread.} There are constants $c\in(0,\frac14]$ and $C$, which depend only on $n$, such that every family as above whose members have spread at most $c$ has a record with error at most $Ch^{\kappa_n}$. This is shown in the next three steps.

\emph{Preparation.} By (r2) we can replace members $P$ by $1-P$. So we can assume that the smallest eigenvalue $\lambda$ of $P$ is at most $\frac12$. Let $A=(P-\lambda)/(1-\lambda)$. Then $0\le A\le2c$, and the commutators of these effects have norm at most $4h$. If a record answers $A$ with probability $p$ and error $\eps$, the answer $\lambda+(1-\lambda)p$ for $P$ has error at most $\eps$. By Lemma~\ref{lem:basis} we can assume that all off-diagonal entries of all $A$ have modulus at most $\omega=2L_n\sqrt h$. We write each $A$ as in Lemma~\ref{lem:pivot} and put $T=2^n\omega$. So $p_i|u_l^i|\le T/2$.

\emph{The measurement.} Let $\Theta\ge1$ be a constant, and define $z>0$ by $z^{n-1}=\Theta T^n$. For the numbers $q=2^{-j}$, $j\in\Z$, with $z\le q\le4c$ let
\[
r_q=\sqrt{z/q}\le1,\qquad \rho_q=\min(1,T/q) .
\]
The outcomes are triples $(i,q,g)$, where $1\le i\le n$ and $g$ is a vector with coordinates $g_l\in\Z+i\Z$ for $l\ne i$ and $g_i=0$, whose real and imaginary parts have modulus at most $\rho_q/r_q+1$. Here the symbol $i$ in $\Z+i\Z$ is the imaginary unit. The operator of this outcome is
\[
M_{i,q,g}=q\,\proj{e_i+r_qg} .
\]
There is one more outcome, with the operator $1-\sum M_{i,q,g}$ and the answer no to every question. We have to show that $\sum\norm{M_{i,q,g}}\le1$. The real and imaginary parts of the coordinates of $r_qg$ have modulus at most $\rho_q+r_q\le2$. So $\norm{M_{i,q,g}}\le Cq$. For given $i$ and $q$ the number of $g$ is at most $(2\rho_q/r_q+3)^{2n-2}\le C\bigl((\rho_q^2q/z)^{n-1}+1\bigr)$. Hence
\[
\sum\norm{M_{i,q,g}}\le C\sum_qq+C\sum_{q\le T}q\Bigl(\frac qz\Bigr)^{n-1}+C\sum_{q>T}q\Bigl(\frac{T^2}{qz}\Bigr)^{n-1} .
\]
All sums are over powers of $2$. The first is at most $8c$. In the second the terms are $q^nz^{1-n}$, and the sum is at most $2T^nz^{1-n}=2/\Theta$. In the third the terms are $T^{2n-2}z^{1-n}q^{2-n}$. Since $n\ge3$, they decrease at least by the factor $2$ when $q$ is doubled, and the sum is at most $2T^nz^{1-n}=2/\Theta$. So $\sum\norm{M_{i,q,g}}\le C(c+1/\Theta)$. We choose $c$ small and $\Theta$ large enough, depending on $n$, to make this at most $1$. This is the only place where $n\ge3$ is used. For $n=2$ the third sum has a logarithm.

\emph{The answers.} Let $\hatf(x)=\max(0,1-|x|)$. For real $x$ we have $\sum_{g\in\Z}\hatf(x-g)=1$ and $\sum_{g\in\Z}g\hatf(x-g)=x$. Let $u\in\C^n$ with $u_i=0$ have coordinates of modulus at most $\rho_q$. For each of the $2n-2$ real and imaginary parts $x$ of the coordinates $u_l$, $l\ne i$, with the corresponding part $g'$ of $g$, take the number $\hatf(x/r_q-g')$, and let $\alpha_g(u)\in[0,1]$ be the product of these numbers. Then $\alpha_g(u)=0$ for all $g$ outside the range used above, $\sum_g\alpha_g(u)=1$ and $\sum_g\alpha_g(u)r_qg=u$. If $\alpha_g(u)\ne0$, each real and imaginary part of a coordinate of $r_qg-u$ has modulus at most $r_q$. Therefore
\begin{equation}\label{eq:var}
\sum_g\alpha_g(u)\proj{e_i+r_qg}=\proj{e_i+u}+\sum_g\alpha_g(u)\proj{r_qg-u} ,
\end{equation}
and the last sum has norm at most $2(n-1)r_q^2$.

Let $A=\sum_ip_i\proj{e_i+u^i}$ be a question. For each $i$ with $p_i>0$ let $q_i$ be the power of $2$ with $p_i\le q_i<2p_i$. Then $q_i<4c$. If $q_i\ge z$, then $|u^i_l|\le\min(1,T/(2p_i))\le\rho_{q_i}$, and the outcome $(i,q_i,g)$ gets the answer $(p_i/q_i)\alpha_g(u^i)\in[0,1]$. All outcomes that get no answer in this way, for any $i$, get the answer $0$. By~\eqref{eq:var} the error is a sum over $i$. If $q_i<z$, the contribution of $i$ is $p_i\norm{e_i+u^i}^2\le zn$. Otherwise it is at most $p_i\cdot2(n-1)r_{q_i}^2\le2nz$. So the error is at most $2n^2z=Ch^{n/(2n-2)}$.

\emph{Conclusion.} If all members of the family have spread at most $c$, we are done. Otherwise some member has two consecutive eigenvalues with a gap of at least $c/n$. Cut it there. By Lemma~\ref{lem:cut}(b) the off-diagonal blocks of all members have norm at most $nh/c$. By Lemma~\ref{lem:block} the diagonal blocks have commutators of norm at most $h+2(nh/c)^2\le C'h$ with $C'=1+2n^2/c^2$. By the induction hypothesis the blocks have records with errors at most $Ch^{\kappa_n}$, since $h\le1$ and $\kappa_m\ge\kappa_n$ for $2\le m<n$. So by Lemma~\ref{lem:block} the family has a record with error at most $Ch^{\kappa_n}+nh/c\le C_nh^{\kappa_n}$. This completes the induction and the proof of Theorem~\ref{thm:one}(a).\qed

\section{Groups of \texorpdfstring{$k$}{k} particles}\label{sec:general}

We prove Theorem~\ref{thm:general}. Part (b) is proved at the end. For part (a) let $k\ge2$ and $d\ge1$. In this section $C$ stands for constants that depend only on $k$ and $d$ and may change from line to line, and \emph{bounded} means bounded by such a constant. By (r1) we can assume that $\delta<1$. Let $0<\delta<1$ until the end of the proof of (a), where we treat $\delta=0$. Let $(P_i)_{i\in I}$ be a $(k,d,\delta)$-list on a system with the set $V$ of sites, and let $E_i$ with $|E_i|\le k$ be the given set on which $P_i$ is supported. If $E_i=\emptyset$, then $P_i$ is a number and is answered exactly. So let $1\le|E_i|\le k$. Let
\[
N=d^k,\qquad \eta=\delta^{1/(2k-2)}\in(0,1),\qquad s_j=\eta^{k-j}\quad(1\le j\le k-1).
\]
Then $\delta=\eta^{2k-2}$, $s_1=\eta^{k-1}$, $s_{k-1}=\eta$, and $s_j\le s_{j+1}$ for $1\le j<k-1$. Let $\cA_E$ be the algebra of the operators supported on $E\subseteq V$. If $|E|\le k$, its Hermitian elements form a real space of dimension at most $N^2$, and each of them has at most $N$ distinct eigenvalues. Operators in $\cA_E$ and $\cA_{E'}$ commute if $E\cap E'=\emptyset$.

\subsection*{Parts of questions}
For each $n\le d$ fix unit vectors $\varphi_1,\dots,\varphi_{n^2}\in\C^n$ whose projections form a basis of the $n\times n$ matrices. Then there are matrices $D_a$ with $A=\sum_a\ip{\varphi_a}{A\varphi_a}D_a$ for all $n\times n$ matrices $A$. For $i\in I$ and $\emptyset\ne U\subseteq E_i$ let $\cC_i(U)$ be the set of all operators $\ip\varphi{P_i\varphi}$, where $\varphi$ is a product of vectors, one of the chosen ones for each site of $E_i\setminus U$. We regard them as operators on $\cH$ that are supported on $U$. They are effects, and $\cC_i(E_i)=\{P_i\}$. Expanding at the sites of $U\setminus Y$ we see:
\begin{itemize}
\item[(p1)] If $A\in\cC_i(U)$ and $\emptyset\ne Y\subseteq U$, then $A=\sum_\tau A_\tau D_\tau$ with a bounded number of terms, $A_\tau\in\cC_i(Y)$, $D_\tau\in\cA_{U\setminus Y}$ and $\norm{D_\tau}\le C$.
\item[(p2)] Let $A\in\cC_i(U)$ and $B\in\cC_j(W)$ with $(E_i\setminus U)\cap E_j=\emptyset$ and $(E_j\setminus W)\cap E_i=\emptyset$. Then $\norm{[A,B]}\le\delta$.
\end{itemize}
For (p2) let $A=\ip\varphi{P_i\varphi}$ and $B=\ip\psi{P_j\psi}$. The vectors $\varphi$ and $\psi$ belong to disjoint sets of sites, $P_j$ acts trivially on those of $\varphi$, and $P_i$ on those of $\psi$. So $[A,B]=\ip{\varphi\otimes\psi}{[P_i,P_j]\,\varphi\otimes\psi}$.

\subsection*{Representatives}
\begin{lemma}\label{lem:sel}
For every nonempty set $U$ of at most $k$ sites there is a set $Z_U$ of a bounded number of sites with the following property. Let $A\in\cC_i(U)$ with $(E_i\setminus U)\cap Z_U=\emptyset$, and let $Y$ be a set of at most $k-1$ sites. Then $A=\sum_bc_bA_b$ with at most $N^2$ terms, real numbers $c_b$ with $|c_b|\le1$, and $A_b\in\cC_{i_b}(U)$ for indices $i_b$ with $(E_{i_b}\setminus U)\cap Y=\emptyset$.
\end{lemma}
\begin{proof}
We use the following choice of a basis. Let $\cS$ be a finite set in a real vector space, and let $r$ be the dimension of its span. Then there are $b_1,\dots,b_r\in\cS$ such that every element of $\cS$ is $\sum_jc_jb_j$ with $|c_j|\le1$. To see this, choose $b_1,\dots,b_r\in\cS$ such that their determinant in a fixed basis of the span has the largest modulus. By Cramer's rule $c_j$ is the quotient of two such determinants.

Let $Z^0=\emptyset$. For $t=1,\dots,k$ let $\cS_t$ be the set of all $A$ that lie in $\cC_i(U)$ for some $i$ with $U\subseteq E_i$ and $(E_i\setminus U)\cap Z^{t-1}=\emptyset$. Choose a basis from $\cS_t$ as above and for each of its members an $i$ of this kind. Let $Y_t$ be the union of the sets $E_i\setminus U$ for these at most $N^2$ indices $i$, and $Z^t=Z^{t-1}\cup Y_t$. Put $Z_U=Z^k$. It has at most $k^2N^2$ elements. The sets $Y_1,\dots,Y_k$ are pairwise disjoint. So one of them, $Y_t$, does not meet $Y$. Since $(E_i\setminus U)\cap Z_U=\emptyset$, $A$ is in $\cS_t$, and the basis chosen from $\cS_t$ gives the claim.
\end{proof}

\subsection*{Closed sets and targets}
Let $E$ be a set of at most $k$ sites. We call $U\subseteq E$ \emph{closed in $E$} if $Z_Y\cap E\subseteq U$ for all nonempty $Y\subseteq U$. The set $E$ is closed in $E$, and intersections of closed sets are closed. For $v\in E$ let $\cl_E(v)$ be the smallest set that is closed in $E$ and contains $v$. If $w\in\cl_E(v)$, then $\cl_E(w)\subseteq\cl_E(v)$.
\begin{itemize}
\item[(c1)] Let $U$ be closed in $E$. A subset of $U$ is closed in $U$ if and only if it is closed in $E$. So $\cl_U(v)=\cl_E(v)$ for $v\in U$.
\item[(c2)] There is a bound $D_0\ge1$ that depends only on $k$ and $d$ such that each site $v$ lies in at most $D_0$ sets $W$ with $|W|\le k$ and $\cl_W(v)=W$.
\end{itemize}
For (c1) let $\emptyset\ne Y\subseteq U'\subseteq U$. Then $Z_Y\cap E\subseteq U$ since $U$ is closed, so $Z_Y\cap E=Z_Y\cap U$. For (c2) let $v\in U\subsetneq W$ with $\cl_W(v)=W$. Then $U$ is not closed in $W$. So there is a site in $W\setminus U$ that lies in $Z_Y$ for some nonempty $Y\subseteq U$. Hence $W$ arises from $\{v\}$ by adding sites one at a time, with a bounded number of choices in each of at most $k-1$ steps.

For $1\le|W|\le k$ let the set $\cT_W$ of \emph{targets} on $W$ consist of all $A\in\cC_i(W)$ for all $i$ such that $W\subseteq E_i$ and $W$ is closed in $E_i$. Targets are effects in $\cA_W$, and $P_i\in\cT_{E_i}$. By (p1) and (c1):
\begin{itemize}
\item[(t1)] If $A\in\cT_W$ and $U\ne\emptyset$ is closed in $W$, then $A=\sum_\tau A_\tau D_\tau$ as in (p1) with $A_\tau\in\cT_U$ and $D_\tau\in\cA_{W\setminus U}$.
\item[(t2)] If $A\in\cT_U$ and $B\in\cT_W$, then $\norm{[A,B]}\le N^4\delta$.
\end{itemize}
\emph{Proof of} (t2). If $U\cap W=\emptyset$, the commutator is $0$. Otherwise let $A\in\cC_i(U)$ and $B\in\cC_j(W)$ with $U$ closed in $E_i$ and $W$ closed in $E_j$. Then $(E_i\setminus U)\cap Z_U=\emptyset$ and $|W\setminus U|\le k-1$. So by Lemma~\ref{lem:sel} $A=\sum_bc_bA_b$ with $A_b\in\cC_{i_b}(U)$ and $(E_{i_b}\setminus U)\cap(W\setminus U)=\emptyset$, that is, $(E_{i_b}\setminus U)\cap W=\emptyset$. Fix $b$. The set $E_{i_b}$ contains $U$, so it meets $W$, and $|E_{i_b}\setminus W|\le k-1$. So by Lemma~\ref{lem:sel} $B=\sum_{b'}c'_{b'}B_{b'}$ with $B_{b'}\in\cC_{j'}(W)$, where $j'$ depends on $b'$ and $(E_{j'}\setminus W)\cap E_{i_b}=\emptyset$. Also $(E_{i_b}\setminus U)\cap E_{j'}=\emptyset$, since a site in this set would not be in $W$, and so it would be in $(E_{j'}\setminus W)\cap E_{i_b}$. So (p2) gives $\norm{[A_b,B_{b'}]}\le\delta$, and there are at most $N^4$ pairs.\qed

For each $W$ choose $\cB_W\subseteq\cT_W$ with at most $N^2$ elements such that every $A\in\cT_W$ is $\sum_{B\in\cB_W}c_BB$ with real $|c_B|\le1$. This is possible by the choice of a basis in the proof of Lemma~\ref{lem:sel}. Let
\[
\cL_W=\{\cl_W(v):v\in W\}\setminus\{W\},\qquad L_W=\bigcup_{U\in\cL_W}U,\qquad F_W=W\setminus L_W .
\]
We call $F_W$ the \emph{free part} of $W$. It consists of the $v\in W$ with $\cl_W(v)=W$, because $v\in\cl_W(w)\ne W$ implies $\cl_W(v)\subseteq\cl_W(w)\ne W$. So by (c2) each site lies in the free part of at most $D_0$ sets. If $U=\cl_W(v)\in\cL_W$, then $|U|<|W|$, and $\cl_U(v)=U$ by (c1), so $F_U\ne\emptyset$. Let $\cB_W'$ be the disjoint union of the sets $\cB_U$ with $U\in\cL_W$. It has at most $kN^2$ elements.

\subsection*{Replacement}
The next lemma says that, on a vector which is nearly a joint eigenvector of all operators in $\cB'_W$, a target on $W$ acts nearly like an effect on the free part of $W$.

\begin{lemma}\label{lem:repl}
There is a constant $C$ that depends only on $k$ and $d$ such that, for every $A\in\cT_W$ and all real numbers $\lambda=(\lambda_B)_{B\in\cB'_W}$, there is an effect $A_\lambda\in\cA_{F_W}$ with
\[
\norm{(A-A_\lambda)\psi}\le C\Bigl(\sum_{B\in\cB'_W}\norm{(B-\lambda_B)\psi}^2\Bigr)^{1/2}\qquad\text{for all }\psi\in\cH .
\]
\end{lemma}
\begin{proof}
Consider two copies $\cH\otimes\cH$ of the system. For a set $Y$ of sites let $\Theta_Y$ be the unitary operator that swaps the sites of $Y$ of the first copy with those of the second. Then $\Theta_Y^2=1$, all $\Theta_Y$ commute, and $\Theta_Y\Theta_{Y'}$ is the swap of the sites that lie in exactly one of $Y$ and $Y'$. For $\chi\in\cH\otimes\cH$ let
\[
\rho(\chi)=\sum_{B\in\cB'_W}\bigl(\norm{((B-\lambda_B)\otimes1)\chi}+\norm{(1\otimes(B-\lambda_B))\chi}\bigr) .
\]
Call $Y\subseteq L_W$ a \emph{down-set} if $\cl_W(v)\subseteq Y$ for all $v\in Y$. Unions and intersections of down-sets are down-sets.

\emph{Claim.} For $0\le m\le k$ there is a constant $c_m$ such that
\begin{equation}\label{eq:swap}
\norm{[X,\Theta_Y]\chi}\le c_m\,\rho(\chi)
\end{equation}
for all $\chi$, all down-sets $Y$ with $|Y|\le m$ and all operators $X$ of the form $R\otimes1$ or $1\otimes R$ with $R=A$ or $R\in\cB'_W$.

We use induction on $m$. For $m=0$ we have $\Theta_\emptyset=1$. Let $m\ge1$. Let $R$ be a target on $W'$, where $W'=W$ or $W'\in\cL_W$. Then $W'$ is closed in $W$. The unitary operator $\Theta_{Y\setminus W'}$ commutes with $X$, and $Y\cap W'$ is a down-set. So we can replace $Y$ by $Y\cap W'$ and assume that $\emptyset\ne Y\subseteq W'$. Choose $v\in Y$ with $|\cl_W(v)|$ as large as possible, and let $U=\cl_W(v)\subseteq Y$. Since $v\in L_W$, $U\in\cL_W$.

\emph{Case $U=Y$.} By (c1) $U$ is closed in $W'$. So by (t1) $R=\sum_\tau R_\tau D_\tau$ with $R_\tau\in\cT_U$ and $D_\tau\in\cA_{W'\setminus U}$. Hence $[R\otimes1,\Theta_U]=\Theta_U\sum_\tau(D_\tau\otimes1)(1\otimes R_\tau-R_\tau\otimes1)$. Each $R_\tau$ is $\sum_{B\in\cB_U}c_BB$ with $|c_B|\le1$, and $1\otimes B-B\otimes1=1\otimes(B-\lambda_B)-(B-\lambda_B)\otimes1$. This gives~\eqref{eq:swap}, and the case $1\otimes R$ is the same.

\emph{Case $U\ne Y$.} Let $Y'=\{w\in Y:v\notin\cl_W(w)\}$. This is a down-set without $v$. If $w\in Y\setminus Y'$, then $\cl_W(v)\subseteq\cl_W(w)$. These sets are equal because $|\cl_W(v)|$ is the largest value, so $w\in U$. Hence $Y=Y'\cup U$ and $\Theta_Y=\Theta_{Y'}\Theta_U\Theta_{Y'\cap U}$. All three sets are down-sets with fewer elements than $Y$. So by the induction hypothesis each of these three swaps $\Theta$ satisfies~\eqref{eq:swap} with $c_{m-1}$. In particular $\rho(\Theta\chi)\le(1+2kN^2c_{m-1})\rho(\chi)$ for all $\chi$. Now
\[
[X,\Theta_{Y'}\Theta_U\Theta_{Y'\cap U}]=[X,\Theta_{Y'}]\Theta_U\Theta_{Y'\cap U}+\Theta_{Y'}[X,\Theta_U]\Theta_{Y'\cap U}+\Theta_{Y'}\Theta_U[X,\Theta_{Y'\cap U}]
\]
gives~\eqref{eq:swap} with $c_m=\max\bigl(C,c_{m-1},3c_{m-1}(1+2kN^2c_{m-1})^2\bigr)$, where $C$ is the constant of the first case.

\emph{Proof of the lemma.} The set $L=L_W$ is a down-set. Let $\varphi\in\cH$ be a unit vector for which $\sum_{B\in\cB'_W}\norm{(B-\lambda_B)\varphi}^2$ is smallest. Let $J\psi=\psi\otimes\varphi$ and
\[
A_\lambda=J^*\,\Theta_L(A\otimes1)\Theta_L\,J .
\]
This is an effect. The operator $\Theta_L(A\otimes1)\Theta_L$ acts only on the sites of $W\setminus L=F_W$ in the first copy and on those of $L$ in the second. So $A_\lambda\in\cA_{F_W}$. Since $A\otimes1-\Theta_L(A\otimes1)\Theta_L=-\Theta_L[A\otimes1,\Theta_L]$, \eqref{eq:swap} gives $\norm{(A-A_\lambda)\psi}\le c_k\,\rho(\psi\otimes\varphi)$. For a unit vector $\psi$, by the choice of $\varphi$ and the Cauchy--Schwarz inequality,
\[
\rho(\psi\otimes\varphi)=\sum_{B\in\cB_W'}\bigl(\norm{(B-\lambda_B)\psi}+\norm{(B-\lambda_B)\varphi}\bigr)\le2\sqrt{kN^2}\,\Bigl(\sum_{B\in\cB_W'}\norm{(B-\lambda_B)\psi}^2\Bigr)^{1/2}.\qedhere
\]
\end{proof}

If $\cL_W=\emptyset$, then $F_W=W$, and we take $A_\lambda=A$.

\subsection*{Gates}
For $1\le|W|\le k$ and $B\in\cB_W$ let $B=x_B+\sum_r\gamma_{B,r}Q_{B,r}$ be the cut decomposition~\eqref{eq:dec}. It has at most $N$ cuts. We use two finite sets of \emph{gates}:
\begin{itemize}
\item a \emph{control gate} for each triple $(W,B,r)$ with $|W|\le k-1$, $F_W\ne\emptyset$, $B\in\cB_W$ and $\gamma_{B,r}\ge s_{|W|}$;
\item a \emph{final gate} for each triple $(W,B,r)$ with $|W|\le k$, $B\in\cB_W$ and $\gamma_{B,r}\ge\eta$.
\end{itemize}
A triple of both kinds gives two different gates, one in each set. For a gate $g=(W,B,r)$ write $W_g=W$, $B_g=B$, $F_g=F_W$, $\gamma_g=\gamma_{B,r}$ and $Q_g=Q_{B,r}$. If a set $Y$ has at most $k$ sites, then by (c2)
\begin{equation}\label{eq:deg}
\text{at most }\Delta:=kD_0N^3\text{ gates }g\text{ of each kind have }F_g\cap Y\ne\emptyset .
\end{equation}

Let $\cK$ be the tensor product of $\cH$ with one two-dimensional space for each gate of either kind. We call the latter \emph{bits}, with the basis states $0$ and $1$. Operators on $\cH$ and on bits are also regarded as operators on $\cK$. For a gate $g$ let $X_g$ be the operator that flips its bit, and $n_g$ the projection onto the value $1$ of this bit. Let $\iota\colon\cH\to\cK$ be the isometry $\iota\psi=\ket{0\cdots0}\otimes\psi$. If $G(z)$ is an operator on $\cH$ for each string $z$ of bits, we denote the operator $\sum_z\proj z\otimes G(z)$ by $G$ and call it a \emph{block operator}.

The \emph{label} of $B\in\cB_U$, where $|U|\le k-1$ and $F_U\ne\emptyset$, is the function
\[
\Lambda_B=x_B+\sum_{r:\gamma_{B,r}\ge s_{|U|}}\gamma_{B,r}\,n_{(U,B,r)}
\]
of the control bits, where the $n_{(U,B,r)}$ belong to the control gates. Let $g=(W,B,r)$ be a gate of either kind. Its \emph{controls} are the control gates $(U,B',r')$ with $U\in\cL_W$. For each string $z$ let $H_g(z)=B_\lambda$ be the effect of Lemma~\ref{lem:repl} for $A=B$ and $\lambda_{B'}=\Lambda_{B'}(z)$, $B'\in\cB'_W$. Let $q_g(z)=\chi_\mu(H_g(z))$, where $\mu$ is the midpoint that belongs to the cut $Q_g$ in~\eqref{eq:dec}. This is a projection in $\cA_{F_g}$ that depends only on the bits of the controls of $g$. We define two operators on $\cK$,
\[
u_g=1-q_g+q_gX_g,\qquad w_g=1-Q_g+Q_gX_g .
\]
Since $q_g$ does not depend on the bit of $g$, both are self-adjoint and unitary. The gate $u_g$ will be carried out. The gate $w_g$ is an ideal version that we use only for comparison. If $\cL_W=\emptyset$, then $u_g=w_g$.

If $g\ne h$, neither gate is a control of the other, and $F_g\cap F_h=\emptyset$, then $u_g$ and $u_h$ commute. Indeed, $q_g(z)$ and $q_h(z)$ commute for each $z$, $X_h$ commutes with $q_g$, and $X_g$ with $q_h$. This also holds if $g$ and $h$ have common controls.

\subsection*{The control gates}
By~\eqref{eq:deg} each control gate $g$ has $F_g\cap F_h\ne\emptyset$ for at most $\Delta$ control gates $h$. So the control gates can be colored with $\Delta+1$ colors such that $F_g\cap F_h=\emptyset$ for distinct gates of the same color. The \emph{level} of $g$ is the pair of $|W_g|$ and the color, in lexicographic order. There are at most $(k-1)(\Delta+1)$ levels. Controls of $g$ have a smaller level than $g$. Distinct gates of the same level commute. Let $\U$ be the product of all $u_g$ over the control gates, ordered by level, such that gates of smaller level act first.

The \emph{predecessors} of $g$ are the control gates $h$ of smaller level that are controls of $g$ or have $F_g\cap F_h\ne\emptyset$. There are at most $kN^3+\Delta$ of them. A set $S$ of control gates is \emph{complete} if it contains the predecessors of its members. Since levels decrease from a gate to its predecessors and the number of levels is bounded, every bounded set of control gates lies in a bounded complete set. Let $\U_S$ and $\W_S$ be the products of the $u_g$ and of the $w_g$ with $g\in S$, in the same order as in $\U$.

\emph{Pruning.} If $S$ is complete and $S^c$ is its complement, then $\U=\U_{S^c}\U_S$. Indeed, let $t\notin S$ act before $g\in S$. If the levels are equal, $u_t$ and $u_g$ commute. Otherwise $t$ has the smaller level and is not a predecessor of $g$, so it is no control of $g$ and $F_t\cap F_g=\emptyset$, and $g$ is no control of $t$ because of the levels. So again they commute.

\begin{lemma}\label{lem:control}
\begin{enumerate}
\item[(a)] If $R$ is a target, then $\norm{(R\,\U-\U R)\iota}\le C\eta$.
\item[(b)] If $B\in\cB_U$ with $|U|\le k-1$ and $F_U\ne\emptyset$, then $\norm{(B-\Lambda_B)\U\iota}\le C\eta$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Ideal gates.} Let $S$ be a complete set with a bounded number of elements $h_1,\dots,h_m$, in the order in which they act, and let $J_j=w_{h_j}\cdots w_{h_1}\iota$. Since all gaps of control gates are at least $s_1$, Lemma~\ref{lem:cut}(a) and (t2) give $\norm{[R,w_g]}=\norm{(X_g-1)[R,Q_g]}\le C\delta/s_1$ for every target $R$ and every control gate $g$. Hence
\begin{equation}\label{eq:i1}
\norm{RJ_j-J_jR}\le C\delta/s_1\qquad\text{for every target }R .
\end{equation}
Let $B\in\cB_U$ as in (b), and suppose that all control gates of $B$, that is, all $g=(U,B,r)$, are among $h_1,\dots,h_j$. Then
\begin{equation}\label{eq:i2}
\norm{(B-\Lambda_B)J_j}\le C(s_{|U|}+\delta/s_1) .
\end{equation}
To see this, note that $B-\Lambda_B$ is the sum of $\gamma_g(Q_g-n_g)$ over these gates and of at most $N$ terms $\gamma_{B,r}Q_{B,r}$ with $\gamma_{B,r}<s_{|U|}$. For a gate $g$ of $B$ write $J_j=J''w_gJ'$, where $J'$ contains the earlier gates and $\iota$. The bit of $g$ has the value $0$ on the range of $J'$. So $n_gw_gJ'=Q_gX_gJ'=Q_gw_gJ'$. Since $n_g$ commutes with $J''$, we get $(Q_g-n_g)J_j=[Q_g,J'']w_gJ'$. Its norm is at most $\sum2\norm{[Q_g,Q_h]}$ over the later gates $h$, and by Lemma~\ref{lem:cut}(a), used twice, each of these bounds is at most $C\delta/(\gamma_gs_1)$. Multiplication by $\gamma_g$ gives~\eqref{eq:i2}.

\emph{Comparison.} We show that
\begin{equation}\label{eq:i3}
\norm{(\U_S-\W_S)\iota}\le C\eta .
\end{equation}
Replacing one gate after the other, we see that the left side is at most $\sum_j\norm{(u_{h_j}-w_{h_j})J_{j-1}}$. Let $g=h_j$, $J=J_{j-1}$, $W=W_g$ and $B=B_g$. If $\cL_W=\emptyset$, the term is $0$. Otherwise $|W|\ge2$. Since $u_g-w_g=(X_g-1)(q_g-Q_g)$, Lemma~\ref{lem:cut}(a) for $(H_g,B,J)$ and for $(B,B,J)$ gives
\[
\norm{(q_g-Q_g)J}\le\norm{q_gJ-JQ_g}+\norm{Q_gJ-JQ_g}\le\frac2{\gamma_g}\bigl(\norm{(H_g-B)J}+2\norm{BJ-JB}\bigr) .
\]
We apply Lemma~\ref{lem:repl} for each string $z$ to the component of $J\psi$ at $z$ and add the squares. This gives
\[
\norm{(H_g-B)J}\le C\max_{B'\in\cB'_W}\norm{(B'-\Lambda_{B'})J} .
\]
Each $B'\in\cB'_W$ belongs to some $\cB_U$ with $U\in\cL_W$, so $|U|\le|W|-1$. Its control gates are controls of $g$, so they are in $S$ and act before $g$. By~\eqref{eq:i1}, \eqref{eq:i2} and $\gamma_g\ge s_{|W|}$,
\[
\norm{(u_g-w_g)J}\le\frac C{s_{|W|}}\Bigl(s_{|W|-1}+\frac\delta{s_1}\Bigr)=C\bigl(\eta+\eta^{|W|-1}\bigr)\le C\eta ,
\]
because $\delta/(s_1s_{|W|})=\eta^{(2k-2)-(k-1)-(k-|W|)}=\eta^{|W|-1}$. This proves~\eqref{eq:i3}.

\emph{Conclusion.} (a) Let $R$ be a target on $W$. Let $S$ be a bounded complete set that contains all control gates $t$ with $F_t\cap W\ne\emptyset$. By~\eqref{eq:deg} there is such a set. If $t\notin S$, then $R$ commutes with $u_t$. So by pruning $\norm{(R\,\U-\U R)\iota}=\norm{(R\,\U_S-\U_SR)\iota}$. By~\eqref{eq:i3} we can replace $\U_S$ by $\W_S$ at the cost of $C\eta$. Then~\eqref{eq:i1} gives the claim, since $\delta/s_1=\eta^{k-1}\le\eta$.

(b) Let $S$ be a bounded complete set that contains all control gates $t$ with $F_t\cap U\ne\emptyset$. The control gates of $B$ are among them, because their free part is $F_U\ne\emptyset$. If $t\notin S$, then $u_t$ commutes with $B$, and with $\Lambda_B$, which depends only on the bits of other gates. So $\norm{(B-\Lambda_B)\U\iota}=\norm{(B-\Lambda_B)\U_S\iota}$. Now use~\eqref{eq:i3} and~\eqref{eq:i2}, where $s_{|U|}\le\eta$.
\end{proof}

\subsection*{The final gates}
Let $K_0=\U\iota\colon\cH\to\cK$. For a final gate $f$ all $U\in\cL_{W_f}$ have at most $k-1$ elements and $F_U\ne\emptyset$. So by Lemma~\ref{lem:repl}, used for each string $z$ as above, and by Lemma~\ref{lem:control}, $\norm{H_fK_0-K_0B_f}\le\norm{(H_f-B_f)K_0}+\norm{B_fK_0-K_0B_f}\le C\eta$. With Lemma~\ref{lem:cut}(a) we get
\begin{equation}\label{eq:f0}
\norm{q_fK_0-K_0Q_f}\le C\eta/\gamma_f .
\end{equation}
If $f$ and $h$ are final gates, then by Lemma~\ref{lem:cut}(a), (t2), $\gamma_h\ge\eta$ and $\delta\le\eta^2$,
\begin{equation}\label{eq:f1}
\norm{[Q_f,Q_h]}\le\frac{C\delta}{\gamma_f\gamma_h}\le\frac{C\eta}{\gamma_f} .
\end{equation}

\emph{The order.} We say that final gates $f\ne h$ are in conflict if $F_f\cap F_h\ne\emptyset$. By~\eqref{eq:deg} each is in conflict with at most $\Delta$ others. Color them with the colors $0,\dots,\Delta$ such that gates in conflict have different colors. Let $G=8\Delta$, and let $j_f\ge0$ be the integer with $G^{(\Delta+1)j_f}\le1/\gamma_f<G^{(\Delta+1)(j_f+1)}$. The level of $f$ is $(\Delta+1)j_f$ plus its color. Let $\omega_f=G^{\text{level of }f}$. Then
\begin{equation}\label{eq:om}
\frac1{\gamma_f}\le G^{\Delta+1}\omega_f,\qquad \omega_f\le\frac{G^\Delta}{\gamma_f} .
\end{equation}
Gates in conflict have different levels. If $f$ and $h$ are not in conflict, $u_f$ and $u_h$ commute, and $q_f$ commutes with $u_h$. We let the final gates act after $\U$ in order of increasing level, and in any order within a level.

\emph{One step.} Let $K\colon\cH\to\cK$ be the product of some of these gates with $K_0$, and let $h$ be a final gate whose bit is still $0$ on the range of $K$. Let $\eps_h=\norm{q_hK-KQ_h}$ and $K'=u_hK$. We claim the following.
\begin{itemize}
\item[(s1)] If $f$ is in conflict with $h$, then $\norm{q_fK'-K'Q_f}\le\norm{q_fK-KQ_f}+4\eps_h+2\norm{[Q_f,Q_h]}$.
\item[(s2)] $\norm{n_hK'-K'Q_h}\le\eps_h$.
\end{itemize}
For (s1) let $\tilde K=K(1-Q_h)+X_hKQ_h$. Then $K'-\tilde K=(X_h-1)(q_hK-KQ_h)$ has norm at most $2\eps_h$. So it is enough to bound $q_f\tilde K-\tilde KQ_f$. Let $Y=q_fK-KQ_f$. Since $q_f$ commutes with $X_h$,
\[
q_f\tilde K-\tilde KQ_f=Y(1-Q_h)+X_hYQ_h+(X_h-1)K[Q_f,Q_h] .
\]
The bit of $h$ is $0$ on the range of $Y(1-Q_h)$ and $1$ on the range of $X_hYQ_h$. So for each $\psi$ these two terms give orthogonal vectors, and $\norm{Y(1-Q_h)\psi}^2+\norm{YQ_h\psi}^2\le\norm Y^2\norm\psi^2$. This proves (s1). For (s2) let $Y=q_hK-KQ_h$. Since $n_hK'=X_hq_hK$ and $K'=(1-q_h)K+X_hq_hK$,
\[
n_hK'-K'Q_h=X_hq_hK(1-Q_h)-(1-q_h)KQ_h=X_hY(1-Q_h)+YQ_h ,
\]
and the same orthogonality proves (s2).

\emph{All steps.} For a final gate $f$ let $\eps_f=\norm{q_fK-KQ_f}$, where $K$ is the product of $K_0$ and all gates that act before $f$. Gates that are not in conflict with $f$ do not change $\norm{q_fK-KQ_f}$. So by (s1), \eqref{eq:f0}, \eqref{eq:f1} and~\eqref{eq:om} there is a constant $C_1$ with
\[
\eps_f\le C_1\eta\,\omega_f+4\sum_h\eps_h ,
\]
where $h$ runs over the at most $\Delta$ gates in conflict with $f$ that act before $f$. They have a smaller level, so $\omega_h\le\omega_f/G$. By induction along the order, $\eps_f\le2C_1\eta\,\omega_f$, because $4\Delta\cdot2C_1/G=C_1$. With~\eqref{eq:om} this gives $\eps_f\le C\eta/\gamma_f$.

Let $K$ now be the product of $K_0$ and all final gates. It is an isometry. Since $n_f$ commutes with all gates that act after $f$, (s2) gives
\begin{equation}\label{eq:final}
\norm{n_fK-KQ_f}\le\frac{C\eta}{\gamma_f}\qquad\text{for every final gate }f .
\end{equation}

\subsection*{The record}
\begin{lemma}\label{lem:clip}
Let $K$ be an isometry, $Y$ Hermitian, $P$ an effect and $\norm{YK-KP}\le\eps$. Let $\bar Y=\min(1,\max(0,Y))$ in the sense of the functional calculus. Then $\norm{K^*\bar YK-P}\le2\eps$.
\end{lemma}
\begin{proof}
Let $T=\max(0,Y-1)$, so $T\ge0$ and $T^2=T(Y-1)$. Let $m=\norm{K^*TK}$ and let $\psi$ be a unit vector with $K^*TK\psi=m\psi$. Then
\[
\norm{TK\psi}^2=\ip{TK\psi}{(Y-1)K\psi}=\ip{TK\psi}{K(P-1)\psi}+\ip{TK\psi}{(YK-KP)\psi}\le\eps\norm{TK\psi} ,
\]
since the first term on the right is $m\ip\psi{(P-1)\psi}\le0$. So $m\le\norm{TK\psi}\le\eps$. In the same way $T'=\max(0,-Y)$ satisfies $\norm{K^*T'K}\le\eps$. Now $\bar Y=Y-T+T'$, the difference of the positive operators $K^*T'K$ and $K^*TK$ has norm at most $\eps$, and $\norm{K^*YK-P}=\norm{K^*(YK-KP)}\le\eps$.
\end{proof}

We measure all bits after the isometry $K$. The outcomes are the strings $z$, with the operators $M_z=K^*(\proj z\otimes1)K$. For each question $i$ write $P_i=\sum_{B\in\cB_{E_i}}c_BB$ with real $|c_B|\le1$, and let
\[
y_i=\sum_{B\in\cB_{E_i}}c_B\Bigl(x_B+\sum_{r:\gamma_{B,r}\ge\eta}\gamma_{B,r}\,n_{(E_i,B,r)}\Bigr) ,
\]
where the $n_f$ belong to the final gates. This is a real function of $z$. By~\eqref{eq:final} each cut with $\gamma_{B,r}\ge\eta$ contributes at most $C\eta$ to $\norm{y_iK-KP_i}$, and each of the other cuts, which are left out in $y_i$, at most $\eta$. There are at most $N^3$ cuts. So $\norm{y_iK-KP_i}\le C\eta$. Answer question $i$ with yes with probability $\min(1,\max(0,y_i(z)))$. By Lemma~\ref{lem:clip} the error is at most $C\eta=C\delta^{1/(2k-2)}$.

\subsection*{Storage at the sites}
It remains to store the outcome at the sites. The answer to question $i$ reads the bits of the final gates $(E_i,B,r)$.

\emph{Gates without a free part.} Let $f$ be a final gate with $F_f=\emptyset$. Then each $q_f(z)$ is $0$ or $1$, and $q_f$ is a function of the bits of the controls of $f$. The bit of $f$ is $0$ before $u_f$ acts. So if $K'$ is the product of $K_0$ and the gates before $f$, then $n_fu_fK'=q_fX_fK'=q_fu_fK'$. The later gates commute with $n_f$ and with $q_f$, because final gates do not change control bits. Hence $n_fK=q_fK$. So for every $z$ with $M_z\ne0$ the bit of $f$ has the value $q_f(z)$. In the functions $y_i$ we can therefore replace $n_f$ by $q_f$ for all these $f$, and the realized effects do not change. After this no answer reads the bit of a gate without a free part.

\emph{Places.} For each set $W$ with $|W|\le k$ and $F_W\ne\emptyset$ choose a site in $F_W$, and store there the bits of all gates $g$ of both kinds with $W_g=W$. By (c2) each site is chosen for at most $D_0$ sets $W$, and each $W$ has at most $N^3$ gates of each kind. So each site stores at most $2D_0N^3$ bits, which we encode as one of $b=2^{2D_0N^3}$ numbers. Bits of gates without a free part are not stored, and the operators $M_z$ are added up over them. Numbers that do not occur get the operator $0$.

If $F_{E_i}\ne\emptyset$, the answer to question $i$ reads only bits of gates $g$ with $W_g=E_i$. They are stored at a site of $F_{E_i}\subseteq E_i$. If $F_{E_i}=\emptyset$, the answer reads only bits of control gates $g$ with $W_g\in\cL_{E_i}$. They are stored at sites of $F_{W_g}\subseteq W_g\subseteq E_i$. This proves Theorem~\ref{thm:general}(a) for $0<\delta<1$.

\emph{The case $\delta=0$.} Now the list is a $(k,d,\delta')$-list for every $\delta'\in(0,1)$. So it has a record of this form with error at most $C\,\delta'^{1/(2k-2)}$. All these records have the same finite set of outcomes. The operators $M_z$ and the numbers $p_i(z)$ lie in a compact set, and the conditions on them are closed. So for $\delta'\to0$ there is a limit point, and it is a record of this form with error $0$. This completes the proof of Theorem~\ref{thm:general}(a).\qed

\subsection*{The number of outcomes}
Theorem~\ref{thm:general}(b) follows in a few lines from a bound of Nayak~\cite[Theorem~2.3]{Nay99}: if strings of $n$ bits are encoded in $\ell$ qubits such that each single bit can be recovered with probability at least $p\ge\frac12$, then $\ell\ge(1-h(p))n$. The outcome of a record with $m$ outcomes on the basis states is such an encoding with $p=1-\eps$ in any number $\ell\ge\log_2m$ of qubits. Applied to $t$ independent copies, with $\ell=\lceil t\log_2m\rceil$ and $t\to\infty$, the bound gives $\log_2m\ge(1-h(\eps))n$. We give the short proof for this case.

\begin{proof}[Proof of Theorem~\ref{thm:general}(b)]
Let the record have $m$ outcomes. Let $X$ be uniformly distributed on $\{0,1\}^n$, let $Z$ be the outcome of the record in the basis state $\ket X$, and let $Y_j$ be the answer to question $j$ given for $Z$, with $1$ for yes. In the state $\ket x$ the direct test of $P_j$ gives the answer $x_j$ with certainty. So $Y_j\ne X_j$ has probability at most $\eps$. For an outcome $z$ of positive probability let $e_j(z)\le\frac12$ be the smaller one of the conditional probabilities of $X_j=0$ and $X_j=1$ given $Z=z$. Given $Z=z$, the answer $Y_j$ is independent of $X_j$, so it is wrong with probability at least $e_j(z)$. Hence $\E\,e_j(Z)\le\eps$. Since $h$ is concave, and increasing on $[0,\frac12]$, the conditional entropy, in bits, satisfies
\[
H(X_j\mid Z)=\E\,h(e_j(Z))\le h(\E\,e_j(Z))\le h(\eps) .
\]
Therefore $n=H(X)\le H(Z)+H(X\mid Z)\le\log_2m+\sum_jH(X_j\mid Z)\le\log_2m+n\,h(\eps)$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
All three theorems have been proved in Lean~4 (version 4.35.0) with Mathlib. The proofs are in two files. The file \texttt{OneRecord.lean} has 9,928 lines and imports only Mathlib. The file \texttt{OneRecordMore.lean} has 2,625 lines and imports Mathlib and \texttt{OneRecord}. The files \texttt{Challenge/OneRecord.lean} and \texttt{Challenge/OneRecordMore.lean} contain the statements. In the namespace \texttt{OneRecord},
\begin{itemize}
\item \texttt{two\_qubit\_upper} is Theorem~\ref{thm:qubits}(a), \texttt{star\_lower} is~(b) and \texttt{two\_qubit\_commuting} is~(c);
\item \texttt{general\_upper\_stored} is Theorem~\ref{thm:general}(a) and \texttt{storage\_lower} is~(b);
\item \texttt{one\_site\_upper} is Theorem~\ref{thm:one}(a), \texttt{one\_site\_lower} is~(b) and \texttt{one\_qubit\_upper\_three} is~(c).
\end{itemize}
Theorem~\ref{thm:qubits}(c), Theorem~\ref{thm:general} and Theorem~\ref{thm:one}(c) are in the second file, and the others are in the first. The first file has six main theorems. Two of them are superseded by the second file: \texttt{general\_upper} is Theorem~\ref{thm:general}(a) without the storage at the sites, and \texttt{one\_qubit\_upper} is Theorem~\ref{thm:one}(c) with $4\delta$ in the place of $3\delta$. The files, at commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/a4e55c4e794c622efc3eb574f8cdad9f90fbc7f0}{\texttt{a4e55c4e794c}}, are available at
\begin{center}
\url{https://github.com/cozuya/coldharvest-lean-proofs}.
\end{center}
The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal statements have the hypotheses and conclusions of the theorems here. They are written in coordinates. Operators are complex matrices over the configurations of the sites, and that an operator is supported on $E$ is expressed by its entries. A record has outcomes numbered from $0$, and its error is the operator norm of a difference of matrices. In \texttt{star\_lower} the questions are numbered from $0$, and question $j$ acts on the qubits $0$ and $j+1$. In \texttt{general\_upper} and \texttt{general\_upper\_stored} $d=0$ is also allowed, and then there are no sites. The values stored at a site are numbered from $0$, and it is not stated that $b\ge1$. For $d\ge1$ this follows from the theorem for one site of dimension $1$, since a measurement has an outcome. In \texttt{two\_qubit\_commuting} the $\delta_i$ are any numbers with $\norm{[P_i,P_j]}\le\delta_i$ for all $j$. In \texttt{storage\_lower} $n=0$ is also allowed, the bound is stated for the natural logarithm of the number of outcomes, and it is also shown that the questions are a $(1,2,0)$-list. The constants $C$, $c$ and $b$ are only said to exist. Not formalized are the meaning of the error for states, the remarks after the theorems, the remark at the end of Section~\ref{sec:star}, the limits stated in Section~\ref{sec:results} and all comparisons with earlier work.

The proofs in \texttt{OneRecord.lean} follow the same plan as the proofs here and differ in some steps. For one qubit, Lean uses a Gaussian measure on $\C^2$ where we use the uniform measure on the sphere. The bound~\eqref{eq:star} is derived there from an inequality for each pair $S_j,S_l$. The polynomial inequalities for $\Phi$ in Lemma~\ref{lem:coin} are checked on short intervals, with other constants in $\Phi_1$ and $\Phi_2$. For an erased qubit Lean uses anticommuting operators and no Schmidt decomposition. In Lemma~\ref{lem:cut}(a) it has the constant $4/g$, in the step (s1) the error may grow by a constant factor, and in Lemma~\ref{lem:clip} the constant is $3$.

The proofs in \texttt{OneRecordMore.lean} also follow the plan of the proofs here. A question without a free part is answered directly from the bits of the control gates, and the number of values at a site is different. Theorem~\ref{thm:general}(b) is proved without entropy, from the inequality $2^n\lambda^{n\eps}\le m(1+\lambda)^n$ for $0<\lambda\le1$, where $m$ is the number of outcomes. For one qubit Lean uses the same Gaussian measure as in the first file. In Lemma~\ref{lem:small} it shows that the new effects commute with every operator that commutes with all given ones, instead of placing them in an algebra.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited literature was produced by AI systems, as follows.
\begin{itemize}
\item Chris Ozols asked GPT-6.3 Astra (OpenAI) to find the strongest next steps from earlier results of this project. It asked the question of this paper and proved a first version, with an exponent that exists but is far too small to be of use.
\item GPT-6.2 Sol (OpenAI) and Claude Fable 5.2 (Anthropic) each checked that version and pointed this out. Chris Ozols then asked for a stronger version, and GPT-6.3 Astra found, with proofs, the bounds in the first draft of this paper in a new session. These are the six main theorems of \texttt{OneRecord.lean}.
\item GPT-6.2 Sol and Claude Fable 5.2 each checked these proofs in separate sessions.
\item Claude Opus 5.6 (Anthropic) wrote the formal statements of these six theorems, a detailed proof for them, and the Lean proof. GPT-6.2 Sol criticized the statements.
\item GPT-6.3 Astra and Claude Opus 5.6 searched for earlier work on these results.
\item Claude Opus 5.6 wrote the text of this paper and changed some steps of the proofs in it. GPT-6.3 Astra and Claude Fable 5.2 each checked a draft. Claude Opus 5.6 then corrected the text and added the argument on Hastings' method in Section~\ref{sec:results}, which both had sketched.
\item Chris Ozols gave a draft of this paper to GPT-6.3 Astra in the ChatGPT app. It pointed to Zhang's note~\cite{Zha26} and found, with proofs, the storage of the record at the particles with its lower bound, the commuting approximants for pairs of qubits, and the constant $3$ for one qubit.
\item Claude Opus 5.6 checked these, found the other two sources of December 2026~\cite{Tru26,Che26}, changed a step of the storage proof for Lean, and wrote the formal statements and the Lean proofs. GPT-6.2 Sol criticized the statements. Claude Opus 5.6 searched again for earlier work and revised the text.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:general}(a), Theorem~\ref{thm:one}(a) or Theorem~\ref{thm:one}(c), or, for repeated supports, of the constants $2$ and $3$ in Theorem~\ref{thm:qubits}(a) and~(c), in searches through January 4, 2027, but those searches were not exhaustive. The order $\sqrt\delta$ for pairs of qubits with distinct supports was public before this paper, as said in the introduction. The lower bounds, Theorem~\ref{thm:qubits}(b), Theorem~\ref{thm:general}(b) and Theorem~\ref{thm:one}(b), are close to known results or follow from them, as said in Sections~\ref{sec:star}, \ref{sec:general} and~\ref{sec:one}. We would be glad to hear of any work that we missed.

\end{document}